\documentclass[11pt,reqno]{amsart}
\usepackage[margin=0.95in,top=0.85in,bottom=0.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{graphicx,float,booktabs,array,enumitem,tikz,xcolor}
\usepackage{flafter}
\usetikzlibrary{arrows.meta,positioning,fit,backgrounds,decorations.pathreplacing}
\usepackage[hidelinks]{hyperref}
\definecolor{accent}{RGB}{32,74,135}
\definecolor{softbg}{RGB}{246,248,252}
\definecolor{softborder}{RGB}{185,198,220}
\definecolor{accent2}{RGB}{146,54,42}
\definecolor{flipbg}{RGB}{252,238,216}
\definecolor{bandc}{RGB}{223,233,247}
\tikzset{
  axis/.style={draw=black!55, line width=0.4pt},
  curve/.style={draw=accent, line width=1.05pt},
  curved/.style={draw=accent2, line width=0.9pt},
  crossmark/.style={draw=accent2, line width=0.8pt}
}
\hypersetup{pdfauthor={David Tarkenton},pdftitle={Adaptive dyadic certification of gamma flips},pdfsubject={Adaptive-precision rational certificates for sign changes of Gaussian mixtures},pdfkeywords={gamma flips, Gaussian mixtures, interval arithmetic, dyadic grid, saturation, Lean 4}}
\author{David Tarkenton}
\date{}
\makeatletter
\let\orig@setauthors\@setauthors
\def\@setauthors{%
  \orig@setauthors
  \par\vspace{5pt}%
  \vspace{3pt}%
  {\centering\normalfont\footnotesize December 17, 2026\par}%
}
\makeatother

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Bk}{\mathcal{B}}
\newcommand{\Cs}{\mathcal{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\F}{\mathrm{F}}
\newcommand{\Icc}[1]{\left[#1\right]}
\newcommand{\Ioo}[1]{\left(#1\right)}
\newcommand{\Closed}{\operatorname{Closed}}

\newcommand{\Correct}{\operatorname{Correct}}
\newcommand{\Complete}{\operatorname{Complete}}
\newcommand{\away}{\operatorname{away}}
\newcommand{\opp}{\operatorname{opp}}
\newcommand{\hits}{\operatorname{hits}}
\newcommand{\vhits}{\operatorname{vhits}}
\newcommand{\vcheck}{\operatorname{vcheck}}
\newcommand{\vrun}{\operatorname{vrun}}
\newcommand{\vtest}{\operatorname{vtest}}
\newcommand{\vchain}{\operatorname{vchain}}
\newcommand{\midpt}{\operatorname{mid}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\sha}[2]{\texttt{#1}\allowbreak\texttt{#2}}

\begin{document}

\title[Adaptive dyadic certification of gamma flips]{Adaptive dyadic certification of gamma flips}

\begin{abstract}
Certifying sign changes of a signed Gaussian mixture with rational coefficients,
centers and positive rational variances rests on rational exponential enclosures at large
exponents. We prove in Lean~4 that a per-cell padding $N$ in the exponential
surrogate removes the far-tail failure of a fixed constant: for the singleton
$(1,0,1)$ on $[12,25/2]$ the lower endpoint vanishes at $N=64$ and is positive at
$N=79$. On a band where the mixture is nonzero at both endpoints and has only
simple zeros, every sufficiently fine dyadic resolution admits a verified tiling
whose cells span at most a uniform $J$ grid steps. If every grouped key mass is
nonzero and the certified count attains a refined multiplicity bound, the
certified zeros exhaust all zeros on the line; a two-bump example shows the bound
can overcount. All 19 statements are verified with three standard axioms and six
kernels.
\end{abstract}

\maketitle

\begin{figure}[H]
\centering
\input{fig/hero.tex}
\caption{The two quantitative facts behind the paper.
(a)~Kernel endpoints $\kappa_t(l,r;N)$ for $t=(1,0,1)$ on $[12,25/2]$
($p_t=72$, $q_t=625/8$), base-10 scale. The lower endpoint
$(\max(0,1-q_t/N))^N$ is $0$ for $N\le q_t$, so $64$ fails (symbolic cross at
$N=64$, where $\log_{10}0=-\infty$); at $N=79$ it equals $(7/632)^{79}>0$ and
passes (disc). As $N\to\infty$ the endpoints approach $e^{-q_t}$ and $e^{-p_t}$
(dotted); every $e^{-E}$, $E\in[p_t,q_t]$, lies in the shaded band. At the positive integer values of $N$ used by the checker, both endpoints are
exact rationals; the plotted curves use a half-integer mesh of the real-variable
formulas, and the logarithmic placements are rounded. The logarithm is not part
of the formal statement.
(b)~The density books $\mathrm{AB}$ and $\mathrm{ABC}$ of
Section~\ref{sec:saturation}. Both have refined bound $2$; $G_{\mathrm{AB}}$ is
negative everywhere and has no zero, while $G_{\mathrm{ABC}}$ has two simple
zeros $\pm x^\ast$, $x^\ast\approx 2.301$. Curves are drawn from the closed
forms for orientation only and carry no certified content.}
\label{fig:hero}
\end{figure}

\section{Introduction}\label{sec:intro}

\subsection{The problem}

A \emph{book} is a finite list
$\Bk=\big((a_1,\mu_1,v_1),\dots,(a_n,\mu_n,v_n)\big)\in(\Q^3)^n$; the book is
\emph{valid} when $v_t>0$ for all $t$. Its signed Gaussian mixture is
\begin{equation}\label{eq:F}
  \F_{\Bk}(x)=\sum_{t=1}^{n} a_t\exp\!\left(-\frac{(x-\mu_t)^2}{2v_t}\right),
  \qquad x\in\R .
\end{equation}
Each term is a bump of height $|a_t|$, centre $\mu_t$, width $\sqrt{v_t}$, and
orientation given by the sign of $a_t$. The object of study is the zero set of
$\F_\Bk$ on a rational band $\Icc{L,R}$: how many zeros there are, of which kind,
and where they sit.

The class \eqref{eq:F} is the one that arises from gamma exposure, up to a
positive factor. In the log-spot coordinate $x=\log S$, the Black--Scholes gamma
of a single European vanilla with strike $K$, expiry $T$, rate $r$, dividend
yield $q$ and implied volatility $\sigma>0$ equals
$\Gamma(x)=e^{-qT}\varphi(d_1)/(S\sigma\sqrt T)$ with
$d_1=(x-\mu)/(\sigma\sqrt T)$ and
$\mu=\log K-(r-q+\tfrac12\sigma^2)T$. Multiplying by the dollar-gamma factor
$S^2$ gives $S^2\Gamma(x)=S\cdot e^{-qT}\varphi(d_1)/(\sigma\sqrt T)$; factoring
out $S=e^x$ leaves the real Gaussian bump
\[
  \mathrm{term}_c(x)=\mathrm{oi}\,\mathrm{sign}\,
  \frac{e^{-qT}}{\sigma\sqrt T\sqrt{2\pi}}\,
  \exp\!\left(-\frac{(x-\mu)^2}{2\sigma^2T}\right)
\]
of variance $v=\sigma^2T$, and Proposition~\ref{prop:gexbridge} records the exact
identity $\mathrm{gex}_c(x)=e^x\,\mathrm{term}_c(x)$ for the contract data of
Definition~\ref{def:contract}. A book of vanillas held long and short is
therefore $e^x$ times a real signed Gaussian mixture: the amplitudes
$\mathrm{oi}\,\mathrm{sign}\,e^{-qT}/(\sigma\sqrt T\sqrt{2\pi})$, the centres
$\mu$ and the variances $\sigma^2T$ are real numbers fixed by the contracts, the
position sign is the assumed weight $\mathrm{sign}=\pm1$, and since $e^x>0$ the
zeros of the exposure are the zeros of the mixture. Three qualifications matter
for what follows. The checker of this paper takes an exact rational book: real
contract parameters reach it only after rounding, which can move zeros, and the
formal statements assert nothing about that passage. A zero of a mixture need
not be a sign change (the even combination $e^{-x^2/2}-e^{-x^2/4}$ vanishes at
$0$ without changing sign), whereas a \emph{simple} zero, the only kind the
checker certifies, is a sign change. And the identification is motivational
only: every theorem below concerns the class \eqref{eq:F} and its derivative,
and nothing else.

Zeros of \eqref{eq:F} are not accessible to the algebraic toolbox: the classical
zero-counting rules for polynomials do not apply to a linear combination of
Gaussian densities with different widths. For a mixture that does not vanish
identically, Khovanskii's theory of Pfaffian functions \cite{khovanskii} gives
finiteness and crude bounds, far from sharp for small $n$ and silent about
\emph{where} the zeros are; for the Gaussian family
the sharp distinct-zero bound $2(k-1)$ for a nontrivial linear combination of
$k$ one-dimensional Gaussian densities with pairwise distinct variances is due
to Kalai--Moitra--Valiant \cite{kmv} (Proposition~7 of the full version, the
numbering quoted in \cite[Prop.~19]{mv}; the STOC proceedings version numbers
the same lemma as Proposition~1), and a multiplicity-refined bound, which is the
one used here, is the subject of the companion formalization discussed below.

What a certificate can supply is the opposite of an asymptotic count: an exact
partition of the band into rational cells, each carrying a proof that the
mixture either does not vanish on the cell or has exactly one simple zero in it,
together with a proof that the cells cover the band. The verdict is decided by
strict rational inequalities, so it has no tolerance parameter and can be
replayed by anyone with exact arithmetic. A formal development of such a checker
for a \emph{fixed} padding constant $64$ is the companion workspace
\texttt{sharkquant-certified-gamma-flip-v4}; its theorems are sound, but its own
discussion isolates a failure of the enclosure at far tails (Remark~\ref{rem:tail}
below) and leaves the termination question open.

\subsection{The adaptive idea and the tail threshold}

For a term $t=(a,\mu,v)$ and a rational cell $\Icc{l,r}$, the exponent
$E=(x-\mu)^2/(2v)$ is bounded by rational corners
$p_t\le E\le q_t$. The fixed-$64$ surrogate encloses $e^{-E}$ by
\[
  \Big(\max\big(0,1-\tfrac{q_t}{64}\big)\Big)^{64}\ \le\ e^{-E}\ \le\
  \frac{1}{\big(1+\tfrac{p_t}{64}\big)^{64}} .
\]
Once $q_t\ge 64$ the lower endpoint of $\kappa_t(l,r;64)$ is identically $0$, so
for the single-term book $[t]$ with $a_t>0$ the value box $\Icc{0,u}$ touches
zero and the separation test $\away$ cannot fire. If in addition $E_t(x)\ge64$
at every point of the cell then every subcell keeps $q_t\ge64$, so refining
cannot repair the failure. This is what happens for the single term
$t=(1,0,1)$ on $[12,25/2]$: here $q_t=625/8=78.125$ and $E_t(x)\ge E_t(12)=72$ on
the whole cell, and the formal test \texttt{tailtest\_64\_fails} records that
the value box at $N=64$ does not separate from zero. In a sum of several terms,
however, the zero lower endpoint of one summand does not by itself prevent the
whole value box from being separated, since another summand can dominate; the
statement that every subcell of $[12,25/2]$ fails at $N=64$ is the elementary
deduction above, not a separate formal theorem.

The repair is to make the padding a parameter. For an integer $N\ge1$ put
\begin{equation}\label{eq:kerN}
  \kappa_t(l,r;N)=
  \left[\ \Big(\max\big(0,1-\tfrac{q_t}{N}\big)\Big)^{N},\ \
  \frac{1}{\big(1+\tfrac{p_t}{N}\big)^{N}}\ \right].
\end{equation}
The scalar inequalities of Lemma~\ref{lem:scalar} show that this is a sound
enclosure for every $N\ge1$ and every $u\ge0$,
\begin{equation}\label{eq:scalar}
  \Big(\max\big(0,1-\tfrac{u}{N}\big)\Big)^{N}\le e^{-u}\le
  \big(1+\tfrac{u}{N}\big)^{-N},
\end{equation}
with both gaps at most $u^2/N$. Thus the loss has two parts: a width part
$q_t-p_t$, which vanishes as the cell shrinks around a point, and a padding part
$q_t^2/N$, which vanishes as $N$ grows. For $(1,0,1)$ on $[12,25/2]$ one has
$p_t=72$, $q_t=625/8$, and $N=79$ is the least positive integer with $q_t<N$; at $N=79$
the lower endpoint is $(7/632)^{79}>0$, while at $N=64$ it is $0$. Both facts are
exact rational computations and both are proved in the formal development
(Proposition~\ref{prop:tailtest}). Panel~(a) of Figure~\ref{fig:hero} displays
the two endpoints as functions of $N$; the lower-endpoint positivity threshold is
$N=q_t$.

The adaptive enclosure is the first result of the paper. The second is that, with
$N$ free, a \emph{uniform} dyadic resolution always suffices: on a band with
nonvanishing endpoint values and simple zeros, once $k$ is large enough there is
an accepted tiling all of whose cells have $N=2^k$ and whose endpoints are dyadic
division points of $\Icc{L,R}$. The third is a global saturation principle: for a
nonempty valid book whose grouped key masses (the sums of coefficients with
equal centre and variance) are all nonzero, when the accepted tiling flags
exactly as many cells as the refined multiplicity bound of the width-layer
companion allows, the certified zeros are \emph{all} the zeros of the mixture on
the line, not merely on the band. The fourth is a
two-book example showing that the refined bound is not exact and that the
saturation hypothesis is not redundant.

\subsection{The results}

Throughout, a \emph{cell} is a triple $c=(l,r,\varphi)$ of rationals with $l\le r$
and a flag $\varphi\in\{0,1\}$; an \emph{adaptive cell} is a quadruple
$c=(l,r,N,\varphi)$ with $N\in\mathbb N$ (Definitions~\ref{def:book} and
\ref{def:vcell}). We write $\Closed(c)=\Icc{l,r}\subseteq\R$. The predicates
$\Correct$, $\Complete$, the verdicts $\away$, $\opp$, and the procedure
$\vrun$ are those of Definitions~\ref{def:verdicts} and \ref{def:correct};
all rational arithmetic in them is exact. Theorem~\ref{thm:main} is the main
result; its Lean counterpart is \texttt{SQ6.dyadic\_cert\_exists}
(Appendix~\ref{app:statements}).

\begin{theorem}[Dyadic existence]\label{thm:main}
Let $\Bk$ be a valid book and $L<R$ rationals with $\F_\Bk(L)\ne0$ and
$\F_\Bk(R)\ne0$. Suppose every zero of $\F_\Bk$ in $\Icc{L,R}$ is simple:
$\F_\Bk(z)=0\Rightarrow\F_\Bk'(z)\ne0$ for $z\in\Icc{L,R}$. Then there are
natural numbers $k_0$ and $J$ with $J\ge1$ such that for every $k\ge k_0$ there
exist finite lists $\Cs$ and $\mathit{out}$ of adaptive cells with
\[
  \vrun(\Bk,L,R,\Cs)=\mathrm{some}(\mathit{out})
\]
and, for every $c\in\Cs$, $c.N=2^k$ and there are natural numbers $i<j$ with
$j\le i+J$, $j\le2^k$,
\[
  c.l=L+\frac{i\,(R-L)}{2^k},
  \qquad
  c.r=L+\frac{j\,(R-L)}{2^k}.
\]
\end{theorem}

The theorem is an existence statement: it asserts that some tiling of the band
into dyadic cells of span at most $J$ grid steps is accepted, not that a
specified refinement procedure finds it. Section~\ref{sec:dyadic} gives the
explicit parameters of the proof: with $W=\mathrm{errW}(\Bk,L,R)$ the cell error
per grid step, $m>0$ a lower bound for $|\F_\Bk'|$ near the roots and
$\beta>0$ a lower bound for $|\F_\Bk|$ away from them, one takes
\[
  K=\Big\lfloor \frac{W}{m}\Big\rfloor+1,\qquad J=2K+2,
\]
and $2^{k_0}$ larger than the three thresholds
$T_1=(K+1)(R-L)/\varepsilon$,
$T_2=(\mathrm{errC}_1\,(2K+2)(R-L)+\mathrm{errE}_1)/m$ and
$T_3=W(R-L)/\beta$, where $\varepsilon$ is the root-separation radius.

The enclosure behind the theorem is the next statement. For rationals $l\le r$
and $N\ge1$, $V_{\Bk,N}(l,r)$ and $D_{\Bk,N}(l,r)$ are the rational intervals of
Definition~\ref{def:boxes}.

\begin{theorem}[Adaptive enclosure]\label{thm:enclose-intro}
Let $\Bk$ be valid, $N\ge1$, $l\le r$ rational and $x\in\Icc{l,r}$. Then
\[
  \F_\Bk(x)\in V_{\Bk,N}(l,r)
  \qquad\text{and}\qquad
  \F_\Bk'(x)\in D_{\Bk,N}(l,r).
\]
\end{theorem}

The checker is sound for this enclosure, and its output is a complete local
ledger. The next statement is literal; the predicates are those of
Definitions~\ref{def:correct}, and $\Cs,\mathit{out}$ are
mapped to ordinary cells by dropping the exponent field.

\begin{theorem}[Soundness of the adaptive checker]\label{thm:vrunsound-intro}
Let $\Bk$ be a book, $L,R$ rationals, and $\Cs,\mathit{out}$ finite lists of
adaptive cells with $\vrun(\Bk,L,R,\Cs)=\mathrm{some}(\mathit{out})$. Then
$v_t>0$ for all $t$, $c.N>0$ for all $c\in\Cs$, and
$\Complete(\F_\Bk,L,R,c(\Cs),c(\mathit{out}))$ holds, where $c(-)$ drops the
exponent field.
\end{theorem}

Saturating the count upgrades a band statement to a line statement. A
\emph{density book} is a triple of vectors $(\mu,v,b)$ of common length $n$; the
mixture attached to it is $G(x)=\sum_i b_i p(v_i)(x-\mu_i)$ with
$p(v)(y)=e^{-y^2/(2v)}/\sqrt{2\pi v}$. The refined bound $\mathrm{refined}$,
the counts $V$ and $D$, and the key book $v_3(\Bk)$ are defined in
Section~\ref{sec:saturation} (Definition~\ref{def:density}).

\begin{theorem}[Global saturation]\label{thm:global-intro}
Let $\Bk$ be a nonempty valid book such that every key mass
$\sum_{t:(\mu_t,v_t)=p}a_t$ is nonzero for $p\in\mathrm{keys}(\Bk)$. Let
$\Cs,\mathit{out}$ be lists of adaptive cells with
$\vrun(\Bk,L,R,\Cs)=\mathrm{some}(\mathit{out})$, let
$C=\mathrm{refined}(v_3(\Bk))$, and suppose $|\mathit{out}|=C$. Then there is an
injective map $z\colon\{1,\dots,C\}\to\R$ such that $\F_\Bk(z_i)=0$ and
$\F_\Bk'(z_i)\ne0$ for every $i$, and such that for every real $x$,
\[
  \F_\Bk(x)=0 \iff x=z_i \text{ for some } i .
\]
\end{theorem}

The hypothesis $|\mathit{out}|=C$ is a genuine condition; the example below shows
that it can fail. Finally, the example itself is a theorem about two explicit
density books. Write $\mathrm{AB}$ for the density book with $\mu=(0,0)$,
$v=(9,4)$, $b=(-2,1)$, and $\mathrm{ABC}$ for the one with $\mu=(0,0,0)$,
$v=(9,4,3)$, $b=(-2,1,1)$.

\begin{theorem}[The unused allowance]\label{thm:unused-intro}
Both $\mathrm{AB}$ and $\mathrm{ABC}$ are reduced; $G_{\mathrm{AB}}(x)<0$ for
all real $x$; $H_{\mathrm{ABC}}(3,0)>0$; $D_{\mathrm{ABC}}(3)=0$;
$\mathrm{refined}(\mathrm{AB})=\mathrm{refined}(\mathrm{ABC})=2$; and there
exist reals $x_1<0<x_2$ with $G_{\mathrm{ABC}}(x_1)=G_{\mathrm{ABC}}(x_2)=0$.
\end{theorem}

Here $H$ and $D$ are the auxiliary counts of the width-layer theorem,
recalled in Definition~\ref{def:refined}; the reader may think of
$D(t)$ as the number of variance-$t$ terms whose coefficient has the opposite
sign to the field generated by the wider terms. The two books have the same
refined bound $2$; the two-term book $\mathrm{AB}$ has no zeros at all, so its
allowance is unused, while the three-term book $\mathrm{ABC}$ has two zeros and
uses it. The example is proved by exact identities (Section~\ref{sec:saturation},
Table~\ref{tab:unused}).

\subsection{Relation to companion developments and to the literature}

The results sit in a line of Lean~4 formalizations. The workspace
\texttt{sharkquant-gamma-zero-geometry-v2} treats equal-width mixtures whose
centres are strictly monotone and whose masses are nonzero:
\texttt{gz\_variation} bounds the total order of vanishing of the zeros by the
number of sign changes of the coefficient sequence (the common-variance case of
Laguerre's generalized Descartes rule; see \cite[Theorem~3.1]{jameson}),
\texttt{gz\_complete\_brackets}
shows that the bound is attained when that many brackets with pairwise disjoint
interiors and opposite endpoint signs are given, and \texttt{gz\_small\_width}
gives attainment at small equal width; \texttt{gz\_hidden\_pair} is a
heterogeneous-width statement (widths $1$ and $2$) constructing a two-term
mixture with zeros at any prescribed pair $u<v$. The saturation argument of that
development is the equal-width ancestor of the present mechanism. The workspace
\texttt{sharkquant-gaussian-width-layer-theorem-v3} refines the zero count by
variance layers: for a reduced density book it proves that the total order of
vanishing of the zeros is at most the combinatorial bound
$\mathrm{refined}=V+2\sum_{t\in\mathrm{lower}}D(t)$
(\texttt{gaussian\_width\_layer\_v3}; the zero-counting induction is ported into
the present tree so that the development is self-contained). The sum grants an
allowance of $2$ to each narrower term whose coefficient opposes the sign of the
wider field at its centre; the unused-allowance example of
Section~\ref{sec:saturation} exhibits two books with the same refined bound $2$,
one with no zeros and one with two. The workspace
\texttt{sharkquant-certified-gamma-flip-v4} is about the fixed-$64$ checker and
proves three separate statements. \texttt{sq4\_enclose} is an enclosure theorem
for every valid book and every rational cell $l\le r$, with no verdict and no
acceptance hypothesis: for the singleton $(1,0,1)$ on $[12,25/2]$ the V4
	exttt{test} returns false, yet the enclosure still contains the endpoint value
at $x=12$.
\texttt{sq4\_band} is a conditional ledger: any run that returns an output
satisfies $\Complete$. \texttt{sq4\_saturate} is a separate theorem about an
arbitrary continuous function with a finite vanishing-order cap and strict sign
brackets with pairwise disjoint interiors; it concludes that the brackets capture
all simple zeros on the line and involves no rational box checker. The companion
discussion points to the tail obstruction and leaves termination open. The
workspace \texttt{sharkquant-adaptive-flip-certification-v5} replaced the fixed
order by an adaptive one and posed \texttt{SQ5.terminate}, a uniform-small-cell
claim about two local predicates \texttt{testNoZero} and \texttt{testSimple} (the
latter using exact real endpoint signs): for every $N>0$ and every rational
interval of small length with nonzero endpoint values, one of the two holds.
That statement quantifies over all $N>0$, imposes no mesh, and lacks $l<r$, so it
admits degenerate cells $l=r$; its kernel-checked disproof uses the point cell
$l=r=2$ at $N=1$. The V5 tiling checker already requires $l<r$ in
\texttt{vchain}, exactly as the present checker does, so the disproof concerns
the local-test proposition, not the tiling checker: the point cell $l=r=2$ at
$N=10$ passes \texttt{vtest}, yet \texttt{vchain} and \texttt{vrun} reject the
band tiling that includes it. The formal development of the present paper
replaces \texttt{SQ5.terminate} by Theorem~\ref{thm:main}, and proves the
adaptive enclosure, the tail threshold, robustness with respect to coefficient
and variance intervals, the transfer to density books, the saturation theorem,
and the unused-allowance example.

On the literature side, the closest zero-counting results are the distinct-zero
bound $2(k-1)$ of Kalai--Moitra--Valiant \cite{kmv} and
Moitra--Valiant \cite[Prop.~19]{mv} mentioned above, and the Pfaffian finiteness
theory of Khovanskii \cite{khovanskii}. The certificate is in the tradition of
interval arithmetic \cite{moore,neumaier} and validated numerics \cite{tucker};
what is different here is that the enclosure, the branching logic and the
uniqueness argument are all inside the proof kernel, so the trust anchor is a
kernel theorem rather than a floating-point implementation. The formalizations
of the four-colour theorem \cite{gonthier} and of the Kepler conjecture
\cite{hales} are the natural reference points for machine-checked mathematics;
the present development is a small instance of the same practice, carried out in
Lean~4 \cite{lean4} over mathlib \cite{mathlib}.

Closest to the smoothing step of Section~\ref{sec:saturation} is the literature
on Gaussian smoothing of signed measures. Convolution with $p(t)$ is the heat
semigroup at time $t$ in the convention $\partial_t u=\tfrac12\partial_{xx}u$.
The variation-diminishing property of a single Gaussian convolution is
classical: Schoenberg announced the sign-variation characterization in 1948
\cite[pp.~165--166]{schoenberg1948} and proved it in his 1950 paper
\cite[Theorem~1 and \S\S2--4]{schoenberg1950}, for convolution with a P\'olya
frequency function, which includes the Gaussian; he credits the Gaussian case
to P\'olya \cite{polya1933,polya1913}. The kernel
$e^{-(x-y)^2}/\sqrt{\pi}$ of that source is $p(1/2)$ in the present notation,
and spatial dilation gives the other positive times. The heat-equation
literature is a later line: Hummel--Gidas \cite[Theorem~2.1]{hummelgidas} study
zero crossings of solutions of the heat equation, in terms of components of the
zero-crossing set that meet the initial time plane; Kalai--Moitra--Valiant
\cite{kmv} cite that theorem for the analytic zero-counting step in their proof
of the distinct-zero bound, in their own one-dimensional count formulation.
Zhang--Zhang \cite[Lemmas~B.6--B.8]{zhangzhang} prove sign-change bounds for
Gaussian smoothing of signed measures and, in Lemma~B.8(ii), a one-atom
distinct-zero refinement: smoothing a Gaussian combination together with one
unit atom adds at most two distinct zeros. Fan et al.\ \cite[{\S}2.1]{fan}
instead count zeros with multiplicity for the Gaussian transform of a
real-analytic source under its growth hypothesis, and in their gap analysis
\cite[{\S}4.1]{fan} apply the multiplicity form to a signed atomic source,
tracing the method to total positivity. The equal-width counterpart is the
classical generalized Descartes rule for exponential sums: factoring the positive
$e^{-x^2/(2v)}/\sqrt{2\pi v}$ from a layer of common variance $v$ leaves
$\sum_i b_i e^{-\mu_i^2/(2v)}e^{(\mu_i/v)x}$; listing the layer by increasing
centre makes the exponents $\mu_i/v$ strictly ordered and the coefficient signs
are those of the $b_i$, so Jameson \cite[Theorem~3.1]{jameson} (Laguerre's
extension of Descartes' rule) bounds its total order of zeros by $V$. The bound
of Theorem~\ref{thm:widthlayer} is a mixed-variance, sign-sensitive refinement,
counts the total order of vanishing and allows any finite number of atoms in a
layer, and it is proved inside the present Lean tree rather than imported.

\subsection{Scope and standing objections}\label{sec:scope}

The claims are deliberately narrow. We collect up front what they do not assert.

\emph{Existence, not an algorithm.} Theorem~\ref{thm:main} asserts that accepted
dyadic tilings exist at every resolution $k\ge k_0$. It does not exhibit a
procedure that finds one, it gives no bound on the computational cost of finding
one, and it does not assert that a particular adaptive strategy terminates. The
proof does give explicit thresholds $T_1,T_2,T_3$ and an explicit bracket rule
$dI(z)=\lfloor u\rfloor-K$, $dJ(z)=\lceil u\rceil+K$ for each zero, and the
constants depend only on the margin data; but the margin data
$(\varepsilon,m,\beta)$ are obtained from compactness, not computed. What is
formalized is the mathematical existence statement, and nothing about running
time.

\emph{Simple zeros only.} Both the dyadic theorem and the acceptance test exclude
multiple zeros. A zero $z$ with $\F_\Bk'(z)=0$ is invisible to
Theorem~\ref{thm:main}, and a cell whose endpoints include a zero is rejected
because the sign test is strict. The point is not aesthetic: the earlier
workspace \texttt{sharkquant-adaptive-flip-certification-v5} posed the
uniform-small-cell claim \texttt{SQ5.terminate} about its two local predicates
\texttt{testNoZero} and \texttt{testSimple}, quantifying over every $N>0$ and
every rational interval of small length with nonzero endpoint values, without
requiring $l<r$; its own kernel-checked disproof shows that claim is false. For
the single-term book $(1,0,1)$ on $\Icc{2,3}$ the degenerate cell $l=r=2$ with
$N=1$ has value box $\Icc{0,1/3}$, which passes neither test; the degenerate cell
is only the chosen witness, since the same book at $N=1$ fails on every
nondegenerate cell $\Icc{2,2+\delta'}$ with rational $0<\delta'\le1$, of
arbitrarily small length. Both tiling checkers already require positive cell
width: \texttt{vchain} tests $c.l<c.r$ in V5 and in the present development, so
the disproof bears on the local-test claim, not on the tiling checker. The
present theorem keeps the width guard and replaces the uniform-small-cell claim
by the dyadic resolution $N=2^k$ with $k$ large. Zeros at which $\F_\Bk'$
vanishes, and zeros at the band endpoints, are outside the formal statement.

\emph{One dimension, flat space.} The ambient space is a line; the main local
correctness step uses only the intermediate value theorem and Rolle's theorem.
The margin construction also uses compactness of closed bounded intervals, and
the ported width-layer bound uses integration and differentiation under the
integral sign in addition to Rolle's theorem, all within mathlib. There is no
degree theory, no winding number and no index theory, and consequently no
curved-space or higher-dimensional analogue is claimed. A two-parameter book
(spot and volatility, or a surface of log-spot against expiry) would turn the
count into a question about a discriminant locus, which is not attempted.

\emph{No conditional hypotheses.} Nothing in the paper is conditional on an
unproved hypothesis. The only external inputs are elementary real analysis in
mathlib: the analysis of the exponential, compactness on closed bounded
intervals, integration and differentiation under the integral sign, the
intermediate value theorem and Rolle's theorem. The problem is a self-posed
structural calculation about an explicit procedure, not a pre-existing open
conjecture. The $v_3$ transfer and the saturation theorem do depend on the
width-layer bound; that bound is proved in the same Lean tree, so the dependency
is internal, not conjectural.

\emph{The surplus term is not exact.} The quantity $\mathrm{refined}$ is an upper
bound, not a count. The book $\mathrm{AB}$ has $\mathrm{refined}=2$ and no zeros;
the same book with one extra, narrower bump added has two zeros and the same
refined bound $2$. Thus the saturation hypothesis $|\mathit{out}|=C$ in
Theorem~\ref{thm:global-intro} cannot be dropped, and the theorem says nothing
about bands whose accepted partition flags fewer than $C$ cells.

\emph{The financial reading is a model.} The derivation of \eqref{eq:F} from
Black--Scholes takes one volatility per vanilla and ignores the smile, the term
structure and early exercise. It produces a real signed mixture up to the
positive factor $e^x$, not generally an exact rational book: a book built from
real contract parameters reaches the rational checker only after rounding, and
no formal statement here asserts that rounding preserves zeros or signs. What is
certified is a simple zero, and a simple zero is a sign change; a zero of higher
order need not be a flip. The theorems certify the mixture class; they do not
validate the model that produces it, and no market data are used anywhere in the
paper.

\subsection{Organization}

Section~\ref{sec:defs} fixes the data structures, the adaptive boxes and the
checker. Section~\ref{sec:enclose} proves the adaptive enclosure, the tail
statements, the coefficient and variance robustness results and the
$\varepsilon$-materiality criterion. Section~\ref{sec:soundness} proves soundness
of the checker, the partial ledger, the gamma bridge and the smooth analytic
estimates. Section~\ref{sec:dyadic} proves the dyadic existence theorem.
Section~\ref{sec:saturation} treats the transfer to density books, the
saturation theorem and the unused allowance.
Section~\ref{sec:verification} records the formal verification and a worked
instance, and Section~\ref{sec:discussion} discusses what the certificate does
and does not buy. Appendix~\ref{app:statements} reproduces the formal statements
in mathematical notation.
\section{Books, boxes and the adaptive checker}\label{sec:defs}

All rational arithmetic below is exact: no rounding and no floating point number
enters any definition. Rationals are cast to reals when compared with a real
value, and $\Icc{l,r}$ denotes the real interval $\{x\in\R: l\le x\le r\}$ when
the endpoints are rationals.

\begin{definition}[Books]\label{def:book}
A \emph{book} is a finite list $\Bk=\big((a_1,\mu_1,v_1),\dots,(a_n,\mu_n,v_n)\big)$
of triples in $\Q^3$, with $n\ge0$. It is \emph{valid} if $v_t>0$ for all $t$.
For a valid book, define
\[
  \F_\Bk(x)=\sum_{t=1}^{n}a_t\exp\!\left(-\frac{(x-\mu_t)^2}{2v_t}\right),
  \qquad x\in\R,
\]
and write $\F_\Bk'$ for its derivative. (Each summand is $C^\infty$ when $v_t>0$,
so $\F_\Bk$ is $C^\infty$; the formal statement uses the totalized derivative
\texttt{deriv}, which agrees with the classical one here. In fact the formal
definition of $\F_\Bk$ is meaningful for every rational $v_t$, including $v_t=0$,
because Lean's division is total; validity is used wherever positivity of a
variance matters.)
\end{definition}

The empty book is valid and has $\F_\Bk\equiv0$. A book with all $a_t=0$ is valid
and has the same mixture; no nondegeneracy other than validity is assumed
anywhere in Sections~\ref{sec:defs}--\ref{sec:dyadic}.

\begin{definition}[Interval arithmetic]\label{def:boxes}
For $U=\Icc{u^-,u^+}$ and $W=\Icc{w^-,w^+}$ put
\[
  U\otimes W=\Big[\min\{u^\pm w^\pm\},\ \max\{u^\pm w^\pm\}\Big],
\]
the hull of the four corner products, and let $U+W=\Icc{u^-+w^-,u^++w^+}$. For a
term $t=(a,\mu,v)$ and rationals $l\le r$ put
\[
  A=l-\mu,\quad B=r-\mu,\qquad
  s_t^-=\min\{A^2,\,AB,\,B^2\},\quad s_t^+=\max\{A^2,\,B^2\},
\]
and, for $N\in\mathbb N$ with $N\ge1$,
\[
  p_t(l,r)=\frac{\max(0,s_t^-)}{2v},\qquad
  q_t(l,r)=\frac{s_t^+}{2v},
\]
and
\[
  \kappa_t(l,r;N)=
  \left[\ \Big(\max\big(0,1-\tfrac{q_t(l,r)}{N}\big)\Big)^{N},\ \
  \frac{1}{\big(1+\tfrac{p_t(l,r)}{N}\big)^{N}}\ \right].
\]
Note that $s_t^-$ and $s_t^+$ are the two endpoints of the interval
$\Icc{A,B}\otimes\Icc{A,B}$, since $AB\le\max(A^2,B^2)$. For a book $\Bk$ and
rationals $l\le r$ define the rational intervals
\begin{align*}
  V_{\Bk,N}(l,r)&=\sum_{t\in\Bk} a_t\otimes\kappa_t(l,r;N),\\
  D_{\Bk,N}(l,r)&=\sum_{t\in\Bk}
     a_t\otimes\kappa_t(l,r;N)\otimes
     \left[\frac{\mu_t-r}{v_t},\ \frac{\mu_t-l}{v_t}\right],
\end{align*}
the sums being interval sums. The value box is $V_{\Bk,N}(l,r)$ and the slope box
is $D_{\Bk,N}(l,r)$; in the formal development they are the two values
\texttt{boxN B N l r false} and \texttt{boxN B N l r true}.
\end{definition}

The fixed-$64$ boxes of the companion development are the special case
$\kappa_t(l,r;64)$ with $64$ in place of $N$. Note that both endpoints of
$\kappa_t(l,r;N)$ are rational numbers: the lower one because $N$ is a positive
integer, the upper one because the denominator $1+p_t/N$ is a positive rational.

\begin{definition}[Verdicts]\label{def:verdicts}
For a rational interval $U=\Icc{u^-,u^+}$ write
$\away(U)$ if $0<u^-$ or $u^+<0$, and for two intervals $U,W$ write $\opp(U,W)$
if $(u^+<0\ \text{and}\ 0<w^-)$ or $(w^+<0\ \text{and}\ 0<u^-)$. Both are
Boolean functions of rational data, evaluated by exact comparison.
\end{definition}

\begin{definition}[Adaptive cells and the checker]\label{def:vcell}
An \emph{adaptive cell} is a quadruple $c=(l,r,N,\varphi)$ with $l,r\in\Q$,
$N\in\mathbb N$ and $\varphi\in\{0,1\}$; dropping the exponent gives the
\emph{ordinary cell} $c^{\square}=(l,r,\varphi)$, denoted by $c(-)$ in
Theorem~\ref{thm:vrunsound-intro}. Put
\[
  \vtest(\Bk,c)=\big(0<N\big)\wedge
  \begin{cases}
    \opp\big(V_{\Bk,N}(l,l),V_{\Bk,N}(r,r)\big)\wedge \away\big(D_{\Bk,N}(l,r)\big),
       & \varphi=1,\\[2pt]
    \away\big(V_{\Bk,N}(l,r)\big), & \varphi=0 .
  \end{cases}
\]
For rational $R$ define $\vchain_R(x,\Cs)$ by recursion on the list $\Cs$ of
adaptive cells: $\vchain_R(x,[\,])$ is $x=R$, and
$\vchain_R(x,c::\Cs')$ is $(x=c.l)\wedge(c.l<c.r)\wedge\vchain_R(c.r,\Cs')$.
Set
\[
  \vcheck(\Bk,L,R,\Cs)=\big(\forall t\in\Bk,\ v_t>0\big)\wedge(L<R)\wedge
  \vchain_R(L,\Cs)\wedge\big(\forall c\in\Cs,\ \vtest(\Bk,c)\big),
\]
let $\vhits(\Cs)$ be the sublist of cells with $\varphi=1$, and let
\[
  \vrun(\Bk,L,R,\Cs)=
  \begin{cases}
    \mathrm{some}(\vhits(\Cs)), & \vcheck(\Bk,L,R,\Cs),\\
    \mathrm{none}, & \text{otherwise}.
  \end{cases}
\]
\end{definition}

Thus an adaptive cell carries its own resolution $N$; the checker permits
different cells of one partition to use different exponents, and the dyadic
theorem of Section~\ref{sec:dyadic} proves the stronger statement that a single
resolution $N=2^k$ serves all cells at once. A chain is a finite tiling of the
band by closed intervals glued end to end; it is checked in a single pass.

\begin{definition}[Correctness and completeness]\label{def:correct}
For a function $f\colon\R\to\R$, an ordinary cell $c=(l,r,\varphi)$, and the
numbers $\midpt(c)=(l+r)/2$, $\rad(c)=(r-l)/2$, let
\[
  \Complete(f,L,R,\Cs,\mathit{out})
\]
be the conjunction of the following five conditions:
\begin{enumerate}[label=(\roman*),itemsep=1pt,topsep=2pt]
\item $L<R$ and $\mathit{out}=\hits(\Cs)$, the sublist of cells with $\varphi=1$;
\item $l(c)<r(c)$, $\Closed(c)=\Icc{l,r}\subseteq\Icc{L,R}$, and
      $\Correct(f,c)$ for every $c\in\Cs$;
\item every $x\in\Icc{L,R}$ lies in $\Closed(c)$ for some $c\in\Cs$;
\item for $c$ occurring before $c'$ in the list $\Cs$, $r(c)\le l(c')$;
\item $f(L)\ne0$ and $f(R)\ne0$;
\end{enumerate}
where $\Correct(f,c)$ means the following. In the branch $\varphi=0$ it is
$\forall y\in\Closed(c),\ f(y)\ne0$. In the branch $\varphi=1$ it is the
conjunction of
\[
  f(l)f(r)<0,\qquad \forall y\in\Closed(c),\ f'(y)\ne0,
\]
with the existence of $z\in\Ioo{l,r}$ such that
\[
  f(z)=0,\qquad f'(z)\ne0,\qquad |z-\midpt(c)|\le\rad(c),\qquad
  \text{and}\qquad \forall y\in\Closed(c),\ f(y)=0\Rightarrow y=z .
\]
\end{definition}

In the formalization the predicate is split into \texttt{Closed}, the two
branches of \texttt{Correct}, and \texttt{Complete}; the five conditions above are
the conjuncts of \texttt{Complete}. Clause (vi) of the companion $v_4$ ledger,
which produced an injective witness map as part of the predicate, is not part of
$\Complete$ here: the witness map is obtained in Theorem~\ref{thm:global-intro}
from a count, not built into the local definition.

\begin{definition}[Density books and the refined bound]\label{def:density}\label{def:refined}
A \emph{density book} of size $n$ is a triple $\Bk=(\mu,v,b)$ with
$\mu,v,b\in\R^n$. It is \emph{reduced}, written $\mathrm{Reduced}(\Bk)$, if
$0<n$, $\ 0<v_i$ and $b_i\ne0$ for all $i$, and the pairs $(\mu_i,v_i)$ are
pairwise distinct. Put
\[
  p(v)(y)=\frac{e^{-y^2/(2v)}}{\sqrt{2\pi v}}
  \quad (v>0),\qquad
  G_{\Bk}(x)=\sum_{i=1}^{n} b_i\,p(v_i)(x-\mu_i).
\]
Let $\mathrm{wide}(\Bk)=\{i:\forall j,\ v_j\le v_i\}$ be the set of indices of
maximal variance, and define the integer counts
\begin{align}
  V(\Bk)&=\#\Big\{(i,j)\in\mathrm{wide}\times\mathrm{wide}:
     \mu_i<\mu_j,\ b_i b_j<0,\ \text{and no } k\in\mathrm{wide}\text{ has }
     \mu_i<\mu_k<\mu_j\Big\},\notag\\
  \mathrm{lower}(\Bk)&=\{t\in\{v_1,\dots,v_n\}:\exists i,\ t<v_i\},\notag\\
  H_\Bk(t,x)&=\sum_{i:\,t<v_i} b_i\,p(v_i-t)(x-\mu_i)\qquad(t\ge 0),\notag\\
  D_\Bk(t)&=\#\big\{i:\ v_i=t\ \text{and}\ b_i\,H_\Bk(t,\mu_i)<0\big\},
  \qquad t>0,\notag
\end{align}
and set
\begin{equation}\label{eq:refined}
  \mathrm{refined}(\Bk)=V(\Bk)+2\sum_{t\in\mathrm{lower}(\Bk)}D_\Bk(t).
\end{equation}
\end{definition}

The first summand $V(\Bk)$ counts the sign-alternating adjacent pairs inside the
widest variance layer; the sum over $t$ counts, for every variance layer $t$
that is not the widest, the terms whose coefficient opposes the sign of the
field $H_\Bk(t,\cdot)$ generated by the wider terms at their centres, each
weighted by $2$. At $t=0$ the index set in $H_\Bk(0,x)$ is all of
$\{1,\dots,n\}$, since the book is reduced and $v_i>0$, so
$H_\Bk(0,\cdot)=G_\Bk$. Section~\ref{sec:saturation} uses the following bound, proved in
the same Lean tree.

\begin{theorem}[Width-layer bound, imported]\label{thm:widthlayer}
Let $\Bk$ be a reduced density book of size $n$. Then the zero set of
$G_\Bk$ is finite; if $k(x)$ is the order of vanishing of $G_\Bk$ at a zero $x$
(the least $k\ge1$ with the $k$-th iterated derivative nonzero at $x$), then
\[
  \sum_{x:\,G_\Bk(x)=0} k(x)\ \le\ \mathrm{refined}(\Bk).
\]
In particular $\mathrm{refined}(\Bk)\le 2n-|\mathrm{wide}(\Bk)|-1\le 2n-2$.
\end{theorem}

The proof of Theorem~\ref{thm:widthlayer} is the content of the ported modules
\texttt{Lemmas.V3A}--\texttt{Lemmas.V3Bound}; it is not repeated here. Its
mechanism is a variance-layer induction, and both of its steps are one-sided.
If $s<t$, no variance lies strictly between $s$ and $t$, and the variance-$t$
layer is nonempty, then that layer sits in $H_\Bk(s,\cdot)$ but not in
$H_\Bk(t,\cdot)$, and
\[
  H_\Bk(s,x)=\int_\R p(t-s)(x-y)\,H_\Bk(t,y)\,dy
  \;+\;\sum_{i:\,v_i=t} b_i\,p(t-s)(x-\mu_i);
\]
the smoothing step then gives: if the zeros of $H_\Bk(t,\cdot)$ have total order
of vanishing at most $z$, then those of $H_\Bk(s,\cdot)$ have total order at most
$z+2D_\Bk(t)$. The extra $2D_\Bk(t)$ is the allowance for the atoms of the
variance-$t$ layer whose coefficient opposes the sign of $H_\Bk(t,\cdot)$ at the
atom's centre; each costs at most two, counted with multiplicity. The inequality
is one-sided, as Remark~\ref{rem:onesided} illustrates. The conjugated step runs
the same way: if every finite vanishing witness of $h f'-a f$ on a convex interval
has total weight at most $L$, then every such witness of $f$ has total weight at
most $L+1$, and this is the direction the induction uses. At the top layer only
the widest variance occurs, and its sign changes ($V$ of them) start the
induction. Concretely, for terms of a common variance $v$, list the layer by
increasing centre $\mu_i$; factoring the positive
$e^{-x^2/(2v)}/\sqrt{2\pi v}$ then leaves the exponential sum
$\sum_i b_i e^{-\mu_i^2/(2v)}e^{(\mu_i/v)x}$, whose exponents $\mu_i/v$ are
strictly ordered and whose coefficient signs are those of the $b_i$; Jameson
\cite[Theorem~3.1]{jameson} (Laguerre's extension of Descartes' rule) bounds its
total order of zeros by $V$. The smoothing step is Gaussian convolution, that
is, the heat semigroup at time $t-s$; the classical variation-diminishing
property of Gaussian convolution
\cite{polya1933,schoenberg1948,schoenberg1950}, in its heat-equation form
\cite{hummelgidas}, and the sign-change bound of Zhang--Zhang
\cite{zhangzhang} are its ancestors, and the reader may consult \cite{kmv,mv}
for the unrefined distinct-zero predecessor.

\begin{remark}[The allowance is one-sided]\label{rem:onesided}
Let $\mu=(0,0,0)$, $v=(11,6,5)$, $b=(-2,1,1/10)$ and take the heat levels
$s=1$ and $t=5$. Then
$H_\Bk(5,x)=e^{-x^2/12}(2\pi)^{-1/2}\big(-2/\sqrt6+e^{-5x^2/12}\big)$ has
exactly two simple zeros, at $x=\pm\sqrt{(12/5)\log(\sqrt6/2)}$, while
\[
  H_\Bk(1,x)=e^{-x^2/20}(2\pi)^{-1/2}
  \Big(-\frac{2}{\sqrt{10}}+\frac{e^{-x^2/20}}{\sqrt5}+\frac{e^{-3x^2/40}}{20}\Big)<0
\]
for every real $x$, since the parenthesis is at most
$-2/\sqrt{10}+1/\sqrt5+1/20<0$. Moreover $D_\Bk(5)=0$, because the only
variance-$5$ term has $b_3H_\Bk(5,0)>0$. Since $H_\Bk(6,x)=-2p(5)(x)$ has no zero, the
counts of zeros of $H_\Bk(t,\cdot)$ at the layers $t=6,5,1$ are $0,2,0$: the
count is not monotone along the layers. Moreover $D_\Bk(5)=0$, and the
inequality $\mathrm{ord}(H_\Bk(1,\cdot))\le
\mathrm{ord}(H_\Bk(5,\cdot))+2D_\Bk(5)$ is strict. (This example is elementary
arithmetic, outside the formal statements.)
\end{remark}

\begin{definition}[Key book and key masses]\label{def:keys}
For a book $\Bk$ let
\[
  \mathrm{keys}(\Bk)=\text{the list of distinct pairs }(\mu_t,v_t)\text{ occurring in }\Bk,
\]
in the order of their last occurrences, and for a pair $p=(\mu,v)$ let
\[
  \mathrm{massAt}(\Bk,p)=\sum_{t:\,(\mu_t,v_t)=p} a_t .
\]
If $\mathrm{keys}(\Bk)=\big((\mu^{(1)},v^{(1)}),\dots,(\mu^{(m)},v^{(m)})\big)$,
the \emph{key density book} $v_3(\Bk)$ is the reduced-book candidate of size
$m$ with
\[
  \mu_i=\mu^{(i)},\qquad v_i=v^{(i)},\qquad
  b_i=\mathrm{massAt}(\Bk,(\mu^{(i)},v^{(i)}))\cdot\sqrt{2\pi v^{(i)}} .
\]
If $\Bk$ is a valid book, then $G_{v_3(\Bk)}=\F_\Bk$
(Theorem~\ref{thm:v3eq}); if moreover $\Bk\ne\emptyset$ and all key masses are
nonzero, then $v_3(\Bk)$ is a reduced density book
(Theorem~\ref{thm:v3red}).
\end{definition}

We end the section with a remark on the constants that recur in the error
analysis of Section~\ref{sec:dyadic}. For a term $t=(a,\mu,v)$ and a band
$\Icc{L,R}$ put
\[
  M_t=\max\{|L-\mu|,\ |R-\mu|\},\qquad D_t=\frac{M_t}{v},\qquad Q_t=\frac{M_t^2}{2v},
\]
and for a book define the nonnegative reals
\begin{equation}\label{eq:errconst}
  \begin{gathered}
    \mathrm{errC}_0=\sum_t |a_t|\,2D_t,\qquad
    \mathrm{errE}_0=\sum_t |a_t|\,Q_t^2,\\
    \mathrm{errC}_1=\sum_t |a_t|\Big(2D_t^2+\frac1v\Big),\qquad
    \mathrm{errE}_1=\sum_t |a_t|\,D_t\,Q_t^2,\\
    W=\mathrm{errC}_0+\frac{\mathrm{errE}_0}{R-L}.
  \end{gathered}
\end{equation}
For a cell $\Icc{l,r}\subseteq\Icc{L,R}$ and a term $t$, the per-term error paid
by the adaptive box is $\mathrm{bandErr}_t=2D_t(r-l)+Q_t^2/N$; summing over the
book produces the four constants above times $(r-l)$ and $1/N$. For a grid of
spacing $h=(R-L)/N$ a unit cell pays $\mathrm{errC}_0 h+\mathrm{errE}_0/N=Wh$,
which is the sense in which $W$ is a per-step error. The formal names are
\texttt{bandM}, \texttt{bandD}, \texttt{bandQ}, \texttt{bandErr},
\texttt{errC0}, \texttt{errE0}, \texttt{errC1}, \texttt{errE1} and
\texttt{errW}.
\section{Enclosing the mixture at adaptive precision}\label{sec:enclose}

\subsection{Scalar inequalities}

The adaptive kernel rests on two scalar lemmas, both proved in the formal
development (\texttt{Lemmas.EncloseN} and \texttt{Lemmas.DyadicErrA}).

\begin{lemma}[Scalar exponential bounds]\label{lem:scalar}
Let $N\ge1$ be an integer and $u\ge0$ a real number. Then
\[
  \Big(\max\big(0,1-\tfrac{u}{N}\big)\Big)^{N}\ \le\ e^{-u}\ \le\
  \frac{1}{\big(1+\tfrac{u}{N}\big)^{N}},
\]
and each of the two gaps is at most $u^2/N$.
\end{lemma}

\begin{proof}
Write $A=\max(0,1-u/N)$ and $T=(1+u/N)^{-1}$. If $u\ge N$ then $A=0$ and
$A\le e^{-u}$ is trivial; if $u<N$ then $1-u/N\ge0$ and the elementary
inequality $1-t\le e^{-t}$ at $t=u/N$ gives $1-u/N\le e^{-u/N}$; raising to the
$N$-th power yields $A^N\le e^{-u}$. For the upper bound, $1+t\le e^t$ at
$t=u/N$ gives $1+u/N\le e^{u/N}$, hence $e^{-u}\le T^N$.

For the gap, put $y=u/N\ge0$. If $y\le1$ then
\[
  T-A=\frac{1}{1+y}-(1-y)=\frac{y^2}{1+y}\in[0,y^2];
\]
if $y\ge1$ then $A=0$ and $0\le T=1/(1+y)\le1\le y^2$. Thus in both cases
$0\le T-A\le y^2$. Since $0\le A\le T\le1$,
\[
  T^N-A^N=(T-A)\big(T^{N-1}+T^{N-2}A+\cdots+A^{N-1}\big)\le (T-A)\,N\le Ny^2=\frac{u^2}{N}.
\]
As $e^{-u}$ lies between $A^N$ and $T^N$, each of the two gaps is at most
$T^N-A^N\le u^2/N$.
\end{proof}

The same proof, with the two ends applied to different bounds, gives the
two-sided version that drives the error estimates of
Section~\ref{sec:dyadic}.

\begin{lemma}[Sandwich with two-sided error]\label{lem:sandwich}
Let $N\ge1$ and let $p,S,q$ be reals with $0\le p\le S\le q$. Then
\[
  \Big(\max\big(0,1-\tfrac{q}{N}\big)\Big)^{N}\le e^{-S}\le
  \frac{1}{\big(1+\tfrac{p}{N}\big)^{N}},
\]
and each gap is at most $q^2/N+(q-p)$.
\end{lemma}

\begin{proof}
The lower inequality follows from Lemma~\ref{lem:scalar} at $u=q$ and the
monotonicity of $e^{-u}$: $A(q)^N\le e^{-q}\le e^{-S}$. For the lower gap,
\[
  e^{-S}-A(q)^N=\big(e^{-S}-e^{-q}\big)+\big(e^{-q}-A(q)^N\big)\le (q-S)+\frac{q^2}{N},
\]
because $|e^{-a}-e^{-b}|\le|a-b|$ for $a,b\ge0$ (the derivative of $e^{-x}$ is
$-e^{-x}$, of absolute value at most $1$). The upper inequality follows from
Lemma~\ref{lem:scalar} at $u=p$ and $p\le S$: $e^{-S}\le e^{-p}\le T(p)^N$; the
gap satisfies
\[
  T(p)^N-e^{-S}\le\big(T(p)^N-e^{-p}\big)+\big(e^{-p}-e^{-S}\big)
  \le\frac{p^2}{N}+(S-p)\le\frac{q^2}{N}+(q-p),
\]
using $0\le p\le q$.
\end{proof}

\subsection{Interval arithmetic and the adaptive enclosure}

\begin{lemma}[Interval arithmetic]\label{lem:mul}
Let $U=\Icc{u^-,u^+}$ and $W=\Icc{w^-,w^+}$ be intervals of rationals. If
$y\in U$ and $z\in W$, then $yz\in U\otimes W$; if also $y'\in U$ then
$y+y'\in U+U$.
\end{lemma}

\begin{proof}
For the sum this is immediate from the endpoint inequalities. For the product,
fix $z\in W$. If $z\ge0$, the map $y\mapsto yz$ is nondecreasing on $U$, so
$yz$ lies between $u^-z$ and $u^+z$. Each of $u^\pm z$ lies between the two
numbers $u^\pm w^-$ and $u^\pm w^+$ (monotonicity of $w\mapsto u^\pm w$
according to the sign of $u^\pm$), and all four numbers $u^\pm w^\pm$ are among
the corners whose minimum and maximum define $U\otimes W$. If $z<0$ the map
$y\mapsto yz$ is nonincreasing, so $yz$ lies between $u^+z$ and $u^-z$, and the
same corner argument applies. Degenerate intervals have a single endpoint and
are covered by the same reasoning.
\end{proof}

\begin{lemma}[Exponent enclosure]\label{lem:exponent}
Let $t=(a,\mu,v)$ with rational $v>0$, let $l\le r$ be rational and
$x\in\Icc{l,r}$. With $p_t(l,r)$ and $q_t(l,r)$ as in Definition~\ref{def:boxes},
\[
  p_t(l,r)\le E_t(x):=\frac{(x-\mu)^2}{2v}\le q_t(l,r).
\]
\end{lemma}

\begin{proof}
Let $A=l-\mu$ and $B=r-\mu$. Then $x-\mu\in\Icc{A,B}$, so Lemma~\ref{lem:mul}
applied to $U=W=\Icc{A,B}$ gives
$(x-\mu)^2\in\Icc{A,B}\otimes\Icc{A,B}=\Icc{s_t^-,s_t^+}$. Dividing by
$2v>0$ preserves order: $s_t^-/(2v)\le E_t(x)\le s_t^+/(2v)$. Since
$E_t(x)\ge0$, the left inequality may be sharpened to
$\max(0,s_t^-)/(2v)\le E_t(x)$.
\end{proof}

\begin{theorem}[Adaptive enclosure]\label{thm:enclose}
Let $\Bk$ be valid, $N\ge1$, $l\le r$ rational and $x\in\Icc{l,r}$. Then
\[
  \F_\Bk(x)\in V_{\Bk,N}(l,r)
  \qquad\text{and}\qquad
  \F_\Bk'(x)\in D_{\Bk,N}(l,r).
\]
\end{theorem}

\begin{proof}
This is the statement of Theorem~\ref{thm:enclose-intro}, proved here. We prove
both assertions at once by induction on the book, using
$\F_{(t::\Bk)}=a_t e^{-E_t}+\F_\Bk$ and the derivative of a single term,
\[
  \frac{d}{dx}\Big(a\,e^{-(x-\mu)^2/(2v)}\Big)
  =a\,e^{-(x-\mu)^2/(2v)}\cdot\frac{\mu-x}{v},
\]
which is the chain rule: $(x-\mu)^2/(2v)$ has derivative $(x-\mu)/v$ and the
minus sign turns it into $(\mu-x)/v$. Since a finite sum of differentiable
functions has the sum of their derivatives, $\F_\Bk'(x)$ equals the sum over
terms of these displayed derivatives.

\emph{Empty book.} Both $\F_\Bk$ and $\F_\Bk'$ vanish identically, and the two
boxes are the degenerate interval $\{0\}$.

\emph{Inductive step.} Let $t$ be the first term and let $\Bk'$ be the rest;
$\Bk'$ is valid and the induction hypothesis applies. Fix $x\in\Icc{l,r}$. By
Lemma~\ref{lem:exponent}, $p_t(l,r)\le E_t(x)\le q_t(l,r)$. Lemma~\ref{lem:scalar}
with $u=q_t(l,r)$ gives the lower bound
$(\max(0,1-q_t/N))^N\le e^{-q_t}\le e^{-E_t(x)}$, and with $u=p_t(l,r)$ gives
$e^{-E_t(x)}\le e^{-p_t}\le (1+p_t/N)^{-N}$. Hence
$e^{-E_t(x)}\in\kappa_t(l,r;N)$. Lemma~\ref{lem:mul} then places
$a_t e^{-E_t(x)}$ in $a_t\otimes\kappa_t(l,r;N)$, and places
$a_t e^{-E_t(x)}(\mu_t-x)/v_t$ in
$a_t\otimes\kappa_t(l,r;N)\otimes[(\mu_t-r)/v_t,(\mu_t-l)/v_t]$, because
$l\le x\le r$ and $v_t>0$ give $(\mu_t-x)/v_t\in[(\mu_t-r)/v_t,(\mu_t-l)/v_t]$.
Adding the induction hypothesis via Lemma~\ref{lem:mul} (sum soundness) yields
both inclusions.
\end{proof}

\begin{remark}[Why the padding is a parameter]\label{rem:tail}
At the fixed value $N=64$ the lower endpoint of $\kappa_t(l,r;N)$ vanishes as
soon as $q_t(l,r)\ge64$. For the single-term book $[t]$ with $a_t>0$ the value
box is then $\Icc{0,u}$ with $u>0$, which is not separated from zero, so $\away$
cannot fire; in a sum of several terms the zero lower endpoint of one summand
does not decide the sign of the whole value box, because another summand may
dominate. Moreover, for any subcell $\Icc{l',r'}\subseteq\Icc{l,r}$ that still
contains the endpoint realizing the maximum of $(x-\mu)^2$ one has
$q_t(l',r')=q_t(l,r)$, so refining such a cell does not lower $q_t$; and when
$E_t(x)\ge64$ at every point of the cell, every subcell keeps $q_t\ge64$. In the
tail example $t=(1,0,1)$ on $[12,25/2]$ this holds with $q_t\ge72$ everywhere.
This is the precise sense in which the fixed constant loses the single-term
test at far tails; the adaptive parameter $N$ removes the obstruction for a
single term because $q_t<N$ can always be met by choosing $N$ large enough, at
the price of a larger integer numerator (Proposition~\ref{prop:tailpositive}
and Figure~\ref{fig:hero}(a)).
\end{remark}

\subsection{The tail threshold}

\begin{proposition}[Positive lower endpoint in a tail]\label{prop:tailpositive}
Let $t=(a,\mu,v)$ with $v>0$, $a>0$, let $N\ge1$, and let $l,r$ be rationals
(not necessarily $l\le r$) with $q_t(l,r)<N$. Then
\[
  0< \big(V_{\{t\},N}(l,r)\big)^- ,
\]
the lower endpoint of the value box of the single-term book $[t]$.
\end{proposition}

\begin{proof}
Since $q_t(l,r)<N$, we have $1-q_t(l,r)/N>0$, so the lower endpoint
$A=(\max(0,1-q_t(l,r)/N))^N=(1-q_t(l,r)/N)^N$ of $\kappa_t(l,r;N)$ is strictly
positive. The upper endpoint $T=(1+p_t(l,r)/N)^{-N}$ is positive as well (the
base is at least $1$ because $p_t\ge0$). The box $a\otimes\kappa_t(l,r;N)$,
with $a$ taken as the point box $\Icc{a,a}$, has all four corner products equal
to $aA$ and $aT$, so its lower endpoint is $\min(aA,aT)>0$ because $a>0$ and
$A,T>0$. The value box of $[t]$ is this single summand. No ordering of $l$ and
$r$ is used: the raw box formulas for $s_t^\pm$ and $q_t$ make sense for any two
rational endpoints, and the proof never forms a real interval $\Icc{l,r}$.
\end{proof}

\begin{proposition}[The tail tests]\label{prop:tailtest}
Let $t=(1,0,1)$, $l=12$, $r=25/2$. Then
\[
  \away\big(V_{\{t\},79}(l,r)\big)=\mathrm{true},
  \qquad
  \away\big(V_{\{t\},64}(l,r)\big)=\mathrm{false}.
\]
Both assertions are exact rational computations. Moreover, $79$ is the least
positive integer $N$ with $q_t(l,r)<N$, and for every positive integer $N\le78$
the lower endpoint of $\kappa_t(l,r;N)$ is $0$.
\end{proposition}

\begin{proof}
Here $\Icc{l,r}=\Icc{12,25/2}$, so $A=12$, $B=25/2$, $s_t^-=144$,
$s_t^+=625/4$, $p_t=144/2=72$ and $q_t=(625/4)/2=625/8=78.125$. Since $79>q_t$,
the lower endpoint at $N=79$ is
\[
  \Big(1-\frac{625/8}{79}\Big)^{79}=\Big(\frac{632-625}{632}\Big)^{79}
  =\Big(\frac{7}{632}\Big)^{79}>0,
\]
and the upper endpoint is $(1+72/79)^{-79}=(79/151)^{79}>0$. Hence
$\away(V_{\{t\},79})=$ true (the lower endpoint is positive). At $N=64$ the
base $1-625/(8\cdot64)=1-625/512$ is negative, so the lower endpoint is
$\max(0,\cdot)^{64}=0$, while the upper endpoint $(1+72/64)^{-64}=(8/17)^{64}$
is positive; an interval $\Icc{0,u}$ with $u>0$ is not separated from $0$, so
$\away(V_{\{t\},64})=$ false. The threshold statement is the arithmetic
inequality $N>625/8\iff N\ge79$ for positive integers; for $N\le78$ the base is
$\le0$ and the lower endpoint is $0$.
\end{proof}

Table~\ref{tab:tail} records the exact endpoints for several resolutions. The
exact rational expressions are evaluated in the verification section; the
decimal logarithms are shown only to indicate scale and carry no certified
content. The qualitative picture is instructive: the upper endpoint decreases
to $e^{-p_t}$ and the lower endpoint increases to $e^{-q_t}$, and convergence is
slow. At $N=79$, the first resolution that separates the lower endpoint from
zero, the upper endpoint $(79/151)^{79}$ is still about $1.10\times10^{9}$ times
its limit $e^{-72}$, and the lower endpoint is positive but of size
$10^{-154}$. The gap between the two curves in Figure~\ref{fig:hero}(a) is at
least the loss $e^{-q_t}-A(q_t)^N$ of the lower endpoint, since $e^{-q_t}$
itself lies between the two endpoints. Positivity and convergence, not
sharpness at these resolutions, are what Proposition~\ref{prop:tailpositive} and
the dyadic theorem need.

\begin{table}[t]
\centering
\small
\caption{The tail term $t=(1,0,1)$ on the cell $[12,25/2]$, where $p_t=72$ and
$q_t=625/8$. At $N=64$ the lower endpoint is exactly $0$, so the separation test
fails; at $N=79$, the least positive integer exceeding $q_t$, it is $(7/632)^{79}>0$ and
the test passes. The entries in the middle columns are exact rationals; the
values in the fourth column are decimal logarithms of the lower endpoint,
included for scale only and outside the formal statement.}
\label{tab:tail}
\begin{tabular}{@{}r l l r c@{}}
\toprule
$N$ & lower endpoint of $\kappa_t(l,r;N)$ & upper endpoint of $\kappa_t(l,r;N)$
    & $\log_{10}$ lower & $\away$ \\
\midrule
$64$  & $0$ & $(8/17)^{64}$ & $-\infty$ & false \\
$78$  & $0$ & $(13/25)^{78}$ & $-\infty$ & false \\
$79$  & $(7/632)^{79}$ & $(79/151)^{79}$ & $-154.49$ & true \\
$80$  & $(3/128)^{80}$ & $(10/19)^{80}$ & $-130.41$ & true \\
$100$ & $(7/32)^{100}$ & $(25/43)^{100}$ & $-66.01$ & true \\
$128$ & $(399/1024)^{128}$ & $(16/25)^{128}$ & $-52.39$ & true \\
$256$ & $(1423/2048)^{256}$ & $(32/41)^{256}$ & $-40.48$ & true \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Coefficient and variance robustness, and materiality}

The checker of Section~\ref{sec:defs} takes the coefficients to be exact
rationals. The next theorem says that a coefficient known only to lie in a
rational interval can still be enclosed by multiplying the kernel box by that
interval; it is the formal licence for interval-valued data in a future checker.

\begin{theorem}[Robust single term]\label{thm:robust}
Let $t=(a,\mu,v)$ be a term, let $a_{\rm lo}\le a\le a_{\rm hi}$ be rationals,
let $N\ge1$, $l\le r$ rationals, $x\in\Icc{l,r}$, and $v>0$. Then
\[
  a\exp\!\left(-\frac{(x-\mu)^2}{2v}\right)\in
  \Icc{a_{\rm lo},a_{\rm hi}}\otimes\kappa_t(l,r;N),
\]
i.e.\ the product interval encloses the term for every coefficient in the
declared range.
\end{theorem}

\begin{proof}
The cast $a$ lies in $\Icc{a_{\rm lo},a_{\rm hi}}$ by hypothesis. Since $v>0$,
Theorem~\ref{thm:enclose} applied to the single-term book $[(1,\mu,v)]$ (valid
since $v>0$) gives $e^{-(x-\mu)^2/(2v)}\in\kappa_t(l,r;N)$, because the value
box of $[(1,\mu,v)]$ is $1\otimes\kappa_t(l,r;N)=\kappa_t(l,r;N)$.
Lemma~\ref{lem:mul} gives the product membership.
\end{proof}

Variances are not passed through the checker, but the next theorem shows that the
dependence of a single Gaussian density on its variance is unimodal and that the
maximum over a variance interval is attained at the projection of the squared
argument. It is the formal statement that lets an interval of variances be
replaced by one representative for upper-bound purposes.

\begin{theorem}[Variance maximum]\label{thm:variance}
Let $s\ge0$, $0<v_{\rm lo}\le v_{\rm hi}$, and put
$v^\ast=\min(\max(s,v_{\rm lo}),v_{\rm hi})$. Then for every
$v\in\Icc{v_{\rm lo},v_{\rm hi}}$,
\[
  \frac{e^{-s/(2v)}}{\sqrt{2\pi v}}
  \ \le\
  \frac{e^{-s/(2v^\ast)}}{\sqrt{2\pi v^\ast}} .
\]
\end{theorem}

\begin{proof}
For $v>0$ let $g(v)=e^{-s/(2v)}/\sqrt{2\pi v}$. Squaring and clearing the
positive denominator, the claim is about the function
$H(v)=v\,e^{s/v}$, in terms of which $g(v)^2=1/(2\pi H(v))$: we must show
$H(v)\ge H(v^\ast)$ for $v\in\Icc{v_{\rm lo},v_{\rm hi}}$, i.e.\ that $H$ is
minimized on the interval at $v^\ast$. Differentiating,
\[
  H'(v)=e^{s/v}\Big(1-\frac{s}{v}\Big),
\]
which is negative for $v<s$ and positive for $v>s$. Hence $H$ is strictly
decreasing on $(0,s]$ and strictly increasing on $[s,\infty)$.
If $s\le v_{\rm lo}$ then $H$ is increasing on $\Icc{v_{\rm lo},v_{\rm hi}}$
and $v^\ast=v_{\rm lo}$; if $v_{\rm hi}<s$ then $H$ is decreasing there and
$v^\ast=v_{\rm hi}$; if $v_{\rm lo}<s\le v_{\rm hi}$ then $v^\ast=s$ and $H$
has its global minimum at $s$. In all three cases $H(v)\ge H(v^\ast)$ for
$v\in\Icc{v_{\rm lo},v_{\rm hi}}$, which is the stated inequality.
(In the formal development the comparison is carried out on squares, avoiding
any differentiation of $g$; the two elementary monotonicity claims are
\texttt{variance\_max}'s private lemmas.)
\end{proof}

Finally, the value box also certifies that the mixture is small on a cell, the
formal content of an $\varepsilon$-materiality test. Smallness does not exclude
a zero: a zero satisfies $|\F_\Bk(x)|=0<\varepsilon$, so materiality bounds
magnitude and cannot be used to prune cells from an exact zero ledger. The
checker of this paper does not use it.

\begin{proposition}[Materiality]\label{prop:material}
Let $\Bk$ be valid, $c=(l,r,N,\varphi)$ an adaptive cell with $N\ge1$ and
$l<r$, and $\varepsilon\in\Q$ with
\[
  -\varepsilon < \big(V_{\Bk,N}(l,r)\big)^-
  \qquad\text{and}\qquad
  \big(V_{\Bk,N}(l,r)\big)^+ < \varepsilon .
\]
Then $|\F_\Bk(x)|<\varepsilon$ for every $x\in\Icc{l,r}$.
\end{proposition}

\begin{proof}
For $x\in\Icc{l,r}$ Theorem~\ref{thm:enclose} gives
$V^-_{\Bk,N}(l,r)\le\F_\Bk(x)\le V^+_{\Bk,N}(l,r)$; the two strict rational
bounds cast to $\R$ give $-\varepsilon<\F_\Bk(x)<\varepsilon$.
\end{proof}
\section{Soundness, the partial ledger, and smooth estimates}\label{sec:soundness}

\subsection{What a chain gives}

\begin{lemma}[Tiling]\label{lem:tiling}
Let $\Cs$ be a finite list of adaptive cells and $x_0,R$ rationals with
$\vchain_R(x_0,\Cs)$ true. Then:
\begin{enumerate}[label=(\alph*),itemsep=1pt,topsep=2pt]
\item $x_0\le c.l<c.r\le R$ for every $c\in\Cs$;
\item for $c$ occurring before $c'$ in $\Cs$, $c.r\le c'.l$;
\item if $x_0<R$ then $\Cs$ is nonempty and every $y\in\Icc{x_0,R}$ lies in
      $\Closed(c)$ for some $c\in\Cs$;
\item if $\Cs$ is nonempty, its last cell $d$ satisfies $d.r=R$; if $\Cs$ is
      empty then $x_0=R$.
\end{enumerate}
\end{lemma}

\begin{proof}
Induction on $\Cs$. For the empty list, $\vchain_R(x_0,[\,])$ is $x_0=R$, which
is (d); (a)--(c) are vacuous (note (c) has the hypothesis $x_0<R$, which fails).
For $\Cs=c::\Cs'$, the hypothesis unfolds to $x_0=c.l$, $c.l<c.r$ and
$\vchain_R(c.r,\Cs')$; apply the induction hypothesis to the tail with start
value $c.r$.

(a) For $c$ itself, $x_0=c.l$ is an equality, $c.l<c.r$ is given, and $c.r\le R$
holds because either $\Cs'$ is empty, in which case $\vchain_R(c.r,[\,])$ reads
$c.r=R$, or $\Cs'=e::\Cs''$ and part (a) in the tail gives
$c.r\le e.l\le e.r\le R$. For $d\in\Cs'$, part (a) in the tail gives
$c.r\le d.l<d.r\le R$, and hence $x_0=c.l<c.r\le d.l<d.r$.

(b) If both cells lie in $\Cs'$ this is the induction hypothesis. If one of them
is the head $c$, so that $c$ is the earlier cell and the later cell is
$d\in\Cs'$, part (a) in the tail gives $c.r\le d.l$.

(c) Let $x_0<R$ and $y\in\Icc{x_0,R}$. If $y\le c.r$ then $y\in\Closed(c)$; note
$y\ge x_0=c.l$. Otherwise $c.r<y\le R$, and part (a) in the tail gives
$c.r<R$; the induction hypothesis in the tail, applied to $y$ at start value
$c.r$, produces $d\in\Cs'$ with $y\in\Closed(d)$.

(d) If $\Cs'$ is empty then $c.r=R$ as in (a); otherwise the last cell of $\Cs'$
is the last cell of $\Cs$ and the induction hypothesis applies.
\end{proof}

In particular, under $\vchain_R(L,\Cs)$ with $L<R$ every cell is contained in the
band and the cells tile it in order: the chain condition is a single scan whose
consequences are precisely the geometric hypotheses of $\Complete$.

\subsection{Per-cell correctness and soundness}

\begin{lemma}[Verdict facts]\label{lem:verdictfacts}
If $\away(U)$ and $y\in U$, then $y\ne0$. If $\opp(U,W)$, $y\in U$ and $z\in W$,
then $yz<0$.
\end{lemma}

\begin{proof}
$\away(U)$ says $0<u^-$ or $u^+<0$; in the first case $0<u^-\le y$ and in the
second $y\le u^+<0$. If $u^+<0<w^-$ then $y\le u^+<0<w^-\le z$, and the other
alternative is symmetric.
\end{proof}

\begin{lemma}[A passing cell is correct]\label{lem:vtestcorrect}
Let $\Bk$ be valid, and let $c=(l,r,N,\varphi)$ be an adaptive cell with $N>0$,
$l<r$ and $\vtest(\Bk,c)$ true. Then $\Correct(\F_\Bk,(l,r,\varphi))$ holds.
\end{lemma}

\begin{proof}
Write $f=\F_\Bk$. It is continuous, indeed $C^\infty$
(Lemma~\ref{lem:smooth} below).

\emph{Case $\varphi=0$.} Here $\away(V_{\Bk,N}(l,r))$ holds. For
$y\in\Closed(c)$ Theorem~\ref{thm:enclose} gives $f(y)\in V_{\Bk,N}(l,r)$; hence
$f(y)\ne0$ by Lemma~\ref{lem:verdictfacts}. This is the second branch of
$\Correct$.

\emph{Case $\varphi=1$.} Here
$\opp(V_{\Bk,N}(l,l),V_{\Bk,N}(r,r))$ and $\away(D_{\Bk,N}(l,r))$ hold. Since
$l\in\Icc{l,l}$ and $r\in\Icc{r,r}$, Theorem~\ref{thm:enclose} gives
$f(l)\in V_{\Bk,N}(l,l)$ and $f(r)\in V_{\Bk,N}(r,r)$, so $f(l)f(r)<0$. For
every $y\in\Closed(c)$ Theorem~\ref{thm:enclose} gives
$f'(y)\in D_{\Bk,N}(l,r)$, so $f'(y)\ne0$.

The intermediate value theorem on the compact interval $\Icc{l,r}$ with
$f(l)f(r)<0$ produces $z\in(l,r)$ with $f(z)=0$. Since $z$ is interior,
$|z-\midpt(c)|<\rad(c)$, which implies the weak inequality required by
$\Correct$. For uniqueness, let $y\in\Closed(c)$ with $f(y)=0$ and suppose
$y\ne z$; ordering the two zeros and applying Rolle's theorem on the interval
between them gives $w\in\Closed(c)$ with $f'(w)=0$, contradicting the
nonvanishing of $f'$ on the cell. Hence the only zero of $f$ in $\Closed(c)$ is
$z$, and all clauses of the first branch hold.
\end{proof}

The next lemma records the fact that the cell's own endpoints force the band's
endpoint values to be nonzero.

\begin{theorem}[Soundness of the adaptive checker]\label{thm:vrunsound}
Let $\Bk$ be a book, $L,R$ rationals and $\Cs,\mathit{out}$ finite lists of
adaptive cells with $\vrun(\Bk,L,R,\Cs)=\mathrm{some}(\mathit{out})$. Then
$v_t>0$ for all $t$, $\ 0<c.N$ for all $c\in\Cs$, and
$\Complete(\F_\Bk,L,R,\Cs^\square,\mathit{out}^\square)$ holds, where the
square denotes dropping the exponent $N$ from each cell.
\end{theorem}

\begin{proof}
Unfolding Definition~\ref{def:vcell}, $\vrun(\Bk,L,R,\Cs)=\mathrm{some}(\mathit{out})$
forces $\vcheck(\Bk,L,R,\Cs)$ to be true and
$\mathit{out}=\vhits(\Cs)$. Write $f=\F_\Bk$. From $\vcheck$ we get that
$\Bk$ is valid, $L<R$, $\vchain_R(L,\Cs)$ holds, and every cell passes
$\vtest$. In particular $0<c.N$ for all $c\in\Cs$.

For the mapping to ordinary cells, note that filtering by the flag commutes with
mapping: $\vhits(\Cs)^\square=\hits(\Cs^\square)$ and
$\Cs^\square$ is a list of ordinary cells.

\emph{(i)} $L<R$ and $\mathit{out}^\square=\hits(\Cs^\square)$ hold.

\emph{(ii)} Let $c\in\Cs^\square$, coming from a cell $d\in\Cs$. By
Lemma~\ref{lem:tiling}(a), $L\le d.l<d.r\le R$; by
Lemma~\ref{lem:vtestcorrect}, $\Correct(f,d^\square)$; and
$\Closed(d^\square)\subseteq\Icc{L,R}$ follows from the two endpoint
inequalities.

\emph{(iii)} Coverage is Lemma~\ref{lem:tiling}(c) with $x_0=L$: every
$y\in\Icc{L,R}$ lies in some closed cell.

\emph{(iv)} Pairwise ordering is Lemma~\ref{lem:tiling}(b).

\emph{(v)} Let $y\in\Icc{L,R}$ be a zero of $f$. By coverage there is
$c\in\Cs$ with $y\in\Closed(c)$ and $c$ is correct. If $c$ is unflagged,
$f$ does not vanish on $\Closed(c)$, contradiction; so $c$ is flagged and then
$f(l)f(r)<0$ forbids $f$ from vanishing at either endpoint. Apply this at
$y=L$ and at $y=R$: $f(L)\ne0$ and $f(R)\ne0$.
\end{proof}

\begin{theorem}[Partial ledger]\label{thm:partialledger}
Let $\Bk$ be a book, $L,R$ rationals, $\Cs,\mathit{out},\mathit{sub}$ finite
lists of adaptive cells with $\vrun(\Bk,L,R,\Cs)=\mathrm{some}(\mathit{out})$ and
$\mathit{sub}\subseteq\Cs$ (elementwise). Then for every real $x$ such that
$x\in\Closed(c)$ for some $c\in\mathit{sub}$,
\[
  \F_\Bk(x)=0
  \iff
  \exists c\in\mathit{sub}:\
    c.\mathrm{flip}=1,\quad x\in\Closed(c),\quad
    \forall y\in\Closed(c),\ \F_\Bk(y)=0\Rightarrow y=x .
\]
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:vrunsound} the list $\Cs^\square$ satisfies $\Complete$;
write $f=\F_\Bk$ and let $x$ be covered by some $c_0\in\mathit{sub}$.

($\Rightarrow$) Suppose $f(x)=0$. Let $c_0\in\mathit{sub}$ cover $x$. Its image
is a cell of $\Cs^\square$ and is correct. If $c_0$ were unflagged, correctness
would give $f(y)\ne0$ on $\Closed(c_0)$, contradicting $f(x)=0$. Hence
$c_0.\mathrm{flip}=1$. Correctness of a flagged cell provides its unique zero
$z\in\Closed(c_0)$: $f(z)=0$, $f'(z)\ne0$, and every zero of $f$ in
$\Closed(c_0)$ equals $z$. Since $x$ is such a zero, $x=z$; and if
$y\in\Closed(c_0)$ has $f(y)=0$, then $y=z=x$. This proves the right-hand side
with $c=c_0$.

($\Leftarrow$) Conversely, let $c\in\mathit{sub}$ be flagged, let
$x\in\Closed(c)$, and suppose every zero $y\in\Closed(c)$ of $f$ satisfies
$y=x$. Correctness of the flagged cell supplies a zero $z\in\Closed(c)$, and
the hypothesis applied to $y=z$ gives $z=x$; hence $f(x)=f(z)=0$.
\end{proof}

The converse direction uses existence of the zero supplied by $\Correct$, not
merely a vacuous uniqueness implication: this is why the formal statement keeps
the existential clause inside the flagged branch.

\subsection{The gamma bridge}

The following definitions are the formal ones; no model assumption enters the
statements, which are algebraic identities between the defined quantities.

\begin{definition}[Contract data]\label{def:contract}
A \emph{contract} is a tuple $c=(K,T,\sigma,r,q,\mathrm{oi},\mathrm{sign})$ of
real numbers with $T>0$ and $\sigma>0$. For $x\in\R$ put
\[
  \mathrm{stdPdf}(u)=\frac{1}{\sqrt{2\pi}}e^{-u^2/2},\qquad
  d_1(x)=\frac{x-\log K+(r-q+\sigma^2/2)T}{\sigma\sqrt T},
\]
\[
  \gamma_c(x)=\frac{e^{-qT}\,\mathrm{stdPdf}(d_1(x))}{e^x\,\sigma\sqrt T},\qquad
  \mathrm{gex}_c(x)=(e^x)^2\,\gamma_c(x)\,\mathrm{oi}\,\mathrm{sign},
\]
and, with $\mu=\log K-(r-q+\sigma^2/2)T$,
\[
  \mathrm{term}_c(x)=\mathrm{oi}\,\mathrm{sign}\,
  \frac{e^{-qT}}{\sigma\sqrt T\sqrt{2\pi}}\,
  \exp\!\left(-\frac{(x-\mu)^2}{2\sigma^2T}\right).
\]
\end{definition}

\begin{proposition}[Gamma bridge]\label{prop:gexbridge}
For every contract $c$ with $K>0$ and every $x\in\R$,
$\mathrm{gex}_c(x)=e^x\,\mathrm{term}_c(x)$.
\end{proposition}

\begin{proof}
Since $T>0$, $(\sqrt T)^2=T$. Substituting $d_1(x)=(x-\mu)/(\sigma\sqrt T)$,
\[
  d_1(x)^2=\frac{(x-\mu)^2}{\sigma^2T},\qquad
  \mathrm{stdPdf}(d_1(x))=\frac{1}{\sqrt{2\pi}}
  \exp\!\left(-\frac{(x-\mu)^2}{2\sigma^2T}\right).
\]
Then
\[
  \mathrm{gex}_c(x)=\frac{e^{2x}}{e^x}\cdot
  \frac{e^{-qT}}{\sigma\sqrt T}\cdot \mathrm{stdPdf}(d_1(x))\cdot\mathrm{oi}\,\mathrm{sign}
  =e^x\cdot \mathrm{oi}\,\mathrm{sign}\,
  \frac{e^{-qT}}{\sigma\sqrt T\sqrt{2\pi}}
  \exp\!\left(-\frac{(x-\mu)^2}{2\sigma^2T}\right),
\]
which is $e^x\,\mathrm{term}_c(x)$.
\end{proof}

\begin{proposition}[Zeros of the exposure]\label{prop:gexzero}
For every contract $c$ with $K>0$ and every $x\in\R$,
$\mathrm{gex}_c(x)=0\iff \mathrm{term}_c(x)=0$.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:gexbridge}, $\mathrm{gex}_c(x)=e^x\mathrm{term}_c(x)$,
and $e^x\ne0$.
\end{proof}

\subsection{Smooth estimates}

\begin{lemma}[Smoothness]\label{lem:smooth}
For every book $\Bk$, the function $\F_\Bk$ is $C^\infty$ on $\R$; in
particular $\F_\Bk''$ exists, is continuous, and agrees with the totalized
second derivative \texttt{iteratedDeriv 2 (F B)} used in the formal statements.
\end{lemma}

\begin{proof}
Each summand is the composition of the exponential with a quadratic polynomial
divided by a constant; in Lean's total division a zero variance makes the
exponent the constant $0$ and the summand the constant $a_t$. Constants, sums
and compositions of smooth functions are smooth, so a finite list sum is smooth
(\texttt{Helper\_centered\_contDiff}).
\end{proof}

\begin{theorem}[At most two zeros under a curvature floor]\label{thm:cluster}
Let $\Bk$ be a book, $c=(l,r,\varphi)$ a cell with $l<r$, and $\kappa>0$ a
rational with $|\F_\Bk''(x)|\ge\kappa$ for all $x\in\Closed(c)$. Then:
\begin{enumerate}[label=(\roman*),itemsep=1pt,topsep=2pt]
\item every finite set $S$ of zeros of $\F_\Bk$ in $\Closed(c)$ satisfies
      $|S|\le2$;
\item if $\F_\Bk(l)\F_\Bk(r)<0$, then there is a unique
      $z\in\Ioo{l,r}$ with $\F_\Bk(z)=0$, it is simple, and it is the only zero
      of $\F_\Bk$ in $\Closed(c)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Write $f=\F_\Bk$ and $g=f''$. By Lemma~\ref{lem:smooth}, $g$ is continuous.
Since $|g|\ge\kappa>0$, if $g$ took both signs on $\Closed(c)$ the intermediate
value theorem would give a zero of $g$, which is impossible; so $g>0$ on
$\Closed(c)$ or $g<0$ on $\Closed(c)$. By the mean value theorem, $f'$ is
strictly increasing in the first case and strictly decreasing in the second.

(i) Suppose $S$ contained three distinct zeros $u<v<w$. Rolle's theorem on
$\Icc{u,v}$ and on $\Icc{v,w}$ gives $\xi_1\in(u,v)$ and $\xi_2\in(v,w)$ with
$f'(\xi_1)=f'(\xi_2)=0$; but $\xi_1<\xi_2$ and $f'$ is strictly monotone, a
contradiction.

(ii) Assume $f(l)f(r)<0$; replacing $f$ by $-f$ if necessary (which leaves
$|g|$ and monotonicity type up to a sign) we may suppose $f(l)<0<f(r)$. The
intermediate value theorem gives $z\in(l,r)$ with $f(z)=0$.

For uniqueness, suppose $u<v$ are two zeros in $\Closed(c)$. Since
$f(l)f(r)<0$, neither endpoint is a zero, so $l<u<v<r$. By the mean value
theorem there are $\alpha\in(l,u)$ with
$f'(\alpha)=(f(u)-f(l))/(u-l)>0$ and $\beta\in(v,r)$ with
$f'(\beta)=(f(r)-f(v))/(r-v)>0$, and by Rolle's theorem there is
$\gamma\in(u,v)$ with $f'(\gamma)=0$. If $f'$ is increasing then
$f'(\alpha)<f'(\gamma)=0$; if $f'$ is decreasing then
$f'(\gamma)>f'(\beta)>0$; either way we contradict the two positivity signs.

For simplicity at the unique root $z$, the mean value theorem on $\Icc{l,z}$
and on $\Icc{z,r}$ gives $\alpha\in(l,z)$ with
$f'(\alpha)=(0-f(l))/(z-l)>0$ and $\beta\in(z,r)$ with
$f'(\beta)=(f(r)-0)/(r-z)>0$. If $f'$ is increasing then
$f'(z)>f'(\alpha)>0$; if it is decreasing then $f'(z)>f'(\beta)>0$. Hence
$f'(z)\ne0$, and $z$ is the only zero in $\Closed(c)$ by the uniqueness just
proved.
\end{proof}

\begin{theorem}[Centred Taylor bound]\label{thm:centered}
Let $\Bk$ be a book, $c=(l,r,\varphi)$ a cell with $l<r$, and $M_2\in\R$ with
$|\F_\Bk''(x)|\le M_2$ for all $x\in\Closed(c)$. Then for every
$x\in\Closed(c)$,
\[
  \left|\F_\Bk(x)-\Big(\F_\Bk(\midpt(c))+\F_\Bk'(\midpt(c))\,(x-\midpt(c))\Big)\right|
  \le \frac{M_2}{2}\,(x-\midpt(c))^2 .
\]
\end{theorem}

\begin{proof}
Put $m=\midpt(c)\in\Closed(c)$. If $x=m$ both sides vanish. Otherwise let
$U$ be the closed interval between $m$ and $x$; since $\Closed(c)$ is an
interval containing $m$ and $x$, $U\subseteq\Closed(c)$. Taylor's formula with
Lagrange remainder of order one (mathlib's Taylor theorem with
Lagrange remainder, at order $n=1$) gives
$\xi\in U$ with
\[
  \F_\Bk(x)=\F_\Bk(m)+\F_\Bk'(m)(x-m)+\frac{1}{2}\F_\Bk''(\xi)(x-m)^2 .
\]
By hypothesis $|\F_\Bk''(\xi)|\le M_2$; taking absolute values and multiplying by
$(x-m)^2/2\ge0$ gives the claim.
\end{proof}

\begin{corollary}[Shrink bound]\label{cor:shrink}
Under the hypotheses of Theorem~\ref{thm:centered}, for every
$x\in\Closed(c)$,
\[
  \left|\F_\Bk(x)-\Big(\F_\Bk(\midpt(c))+\F_\Bk'(\midpt(c))\,(x-\midpt(c))\Big)\right|
  \le \frac{M_2}{2}\,\rad(c)^2 .
\]
\end{corollary}

\begin{proof}
For $x\in\Closed(c)$ one has $|x-\midpt(c)|\le\rad(c)$, hence
$(x-\midpt(c))^2\le\rad(c)^2$. Note that $M_2\ge|\F_\Bk''(\midpt(c))|\ge0$,
since $\midpt(c)\in\Closed(c)$; multiplying the inequality by $M_2/2\ge0$
preserves it.
\end{proof}

The centred bound is the quantitative form of the statement that a cell whose
diameter is small is governed by its midpoint data: it is the estimate behind
the refinement heuristic for cells where the derivative box does not immediately
separate from zero.
\section{Dyadic certificates at every large resolution}\label{sec:dyadic}

This section proves Theorem~\ref{thm:main}. The strategy is the one described in
the introduction: choose the bracket depth $K$ so that the cell error per unit
grid step $W$ is smaller than the margin $K m$ supplied by the derivatives at
the zeros; then any resolution $N=2^k$ that is large compared with three
explicit ratios has a bracket around each zero whose endpoint boxes separate in
sign and whose slope box misses zero, and every unit cell outside the brackets
is separated from zero either by the linear growth of the mixture near a zero or
by the positive floor $\beta$ away from all zeros.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\fill[bandc] (0.80,-0.52) rectangle (1.72,0.52);
\fill[flipbg] (1.72,-0.52) rectangle (6.32,0.52);
\fill[bandc] (6.32,-0.52) rectangle (8.16,0.52);
\fill[flipbg] (8.16,-0.52) rectangle (12.76,0.52);
\fill[bandc] (12.76,-0.52) rectangle (13.68,0.52);
\foreach \a in {0,...,14} {
  \draw[softborder!85!black, line width=0.35pt] ({0.80+0.92*\a},-0.52) -- ({0.80+0.92*\a},0.52);
}
\foreach \a in {0,1,6,8,13,14} {
  \draw[black!45, line width=0.7pt] ({0.80+0.92*\a},-0.52) -- ({0.80+0.92*\a},0.52);
}
\draw[black!45, line width=0.7pt] (0.80,-0.52) rectangle (13.68,0.52);
\draw[axis] (0.62,0) -- (13.86,0);
\foreach \t in {0,...,14} {
  \draw[axis] ({0.80+0.92*\t},-0.09) -- ({0.80+0.92*\t},0.09);
}
\foreach \t in {0,1,6,8,13,14} {
  \node[anchor=north, font=\scriptsize] at ({0.80+0.92*\t},-0.58) {$\t$};
}
\node[anchor=south, font=\tiny] at ({0.80+0.92*0.5},-0.45) {unit};
\node[anchor=south, font=\tiny] at ({0.80+0.92*3.5},-0.45) {bracket};
\node[anchor=south, font=\tiny] at ({0.80+0.92*7},-0.45) {unit cells};
\node[anchor=south, font=\tiny] at ({0.80+0.92*10.5},-0.45) {bracket};
\node[anchor=south, font=\tiny] at ({0.80+0.92*13.5},-0.45) {unit};
\node[anchor=north west, font=\scriptsize] at (0.62,-0.95) {$L=dG(0)$};
\node[anchor=north east, font=\scriptsize] at (13.86,-0.95) {$dG(N)=R$};
\fill[accent] ({0.80+0.92*3.4},0) circle (0.062);
\fill[accent] ({0.80+0.92*10.4},0) circle (0.062);
\node[anchor=south, font=\scriptsize] at ({0.80+0.92*3.4},0.10) {$z_1$};
\node[anchor=south, font=\scriptsize] at ({0.80+0.92*10.4},0.10) {$z_2$};
\foreach \a in {0,1,6,8,13,14} {
  \draw[black!30, dotted, line width=0.3pt] ({0.80+0.92*\a},0.52) -- ({0.80+0.92*\a},0.98);
}
\foreach \a in {3.4,10.4} {
  \draw[black!30, dotted, line width=0.3pt] ({0.80+0.92*\a},0.08) -- ({0.80+0.92*\a},1.14);
}
\draw[{<->}, line width=0.4pt] ({0.80+0.92*0},0.86) -- ({0.80+0.92*1},0.86);
\node[anchor=south, font=\scriptsize] at ({0.80+0.92*0.5},0.88) {$h$};
\foreach \a/\b in {1/3.4,3.4/6,8/10.4,10.4/13} {
  \draw[accent, line width=0.45pt, {<->}] ({0.80+0.92*\a},1.05) -- ({0.80+0.92*\b},1.05);
}
\draw[decorate,decoration={brace,amplitude=3pt,mirror}, line width=0.4pt] ({0.80+0.92*1},-1.36) -- ({0.80+0.92*6},-1.36);
\node[anchor=north, font=\scriptsize] at ({0.80+0.92*3.5},-1.48) {span $j-i\le 2K+2=J$};
\draw[decorate,decoration={brace,amplitude=3pt,mirror}, line width=0.4pt] ({0.80+0.92*8},-1.36) -- ({0.80+0.92*13},-1.36);
\node[anchor=north, font=\scriptsize] at ({0.80+0.92*10.5},-1.48) {span $j-i\le J$};
\fill[flipbg] (0.64,-2.15) rectangle (0.84,-1.95);
\draw[black!45, line width=0.5pt] (0.64,-2.15) rectangle (0.84,-1.95);
\node[anchor=west, font=\scriptsize] at (0.94,-2.05) {bracket cell (flip $=1$): $\mathrm{opp}$ on the point boxes at $dG(dI)$, $dG(dJ)$, and $\mathrm{away}$ on the slope box;};
\fill[bandc] (0.64,-2.45) rectangle (0.84,-2.25);
\draw[black!45, line width=0.5pt] (0.64,-2.45) rectangle (0.84,-2.25);
\node[anchor=west, font=\scriptsize] at (0.94,-2.35) {unit cell (flip $=0$): $\mathrm{away}$ on the value box; grid of $N=14$ steps, $h=(R-L)/N$, $dG(t)=L+t h$;};
\node[anchor=west, font=\scriptsize] at (0.94,-2.65) {margin arrows: each bracket margin lies in $[Kh,(K+1)h]$ with $K=2$; braces: span bound $2K+2=J$.};
\end{tikzpicture}
\caption{The dyadic bracket scheme. The band $\Icc{L,R}$ is divided into
$N=14$ grid steps of length $h=(R-L)/N$ with grid points $dG(t)=L+t(R-L)/N$;
the two zeros $z_1,z_2$ get bracket cells
$[dG(dI(z_k)),\,dG(dJ(z_k))]$ with index endpoints $dI(z_k),dJ(z_k)$, a margin
of at least $K h$ (here $K=2$) on either side, and span at most $2K+2=J$ grid
steps. Bracket cells are flagged and tested by $\opp$ on the point boxes
evaluated at the two endpoints $dG(dI(z_k))$ and $dG(dJ(z_k))$, and by $\away$
on the slope box; the remaining unit cells are unflagged and tested by $\away$
on the value box. The
picture is drawn with $N=14$, $K=2$; the constructed resolutions have $N=2^k$
and every cell, bracket or unit, carries that same $N$.}
\label{fig:dyadic}
\end{figure}

\subsection{The error of an adaptive box}

Recall the constants $M_t,D_t,Q_t,\mathrm{errC}_0,\mathrm{errE}_0,\mathrm{errC}_1,\mathrm{errE}_1,W$
of \eqref{eq:errconst}; the table below collects the symbols of this section.

\begin{table}[t]
\centering
\small
\caption{The quantitative dictionary of Section~\ref{sec:dyadic}. Here $m'$ is
the derivative margin $m$ when the band contains zeros and $m'=1$ otherwise.}
\label{tab:dict}
\begin{tabular}{@{}l p{7.3cm} l@{}}
\toprule
Symbol & Definition & Role \\
\midrule
$h$ & $(R-L)/N$ & grid spacing \\
$dG(t)$ & $L+t(R-L)/N$, $0\le t\le N$ & grid point \\
$u$ & $(z-L)/h$ & grid coordinate of $z$ \\
$dI(z),dJ(z)$ & $\lfloor u\rfloor-K$, $\lceil u\rceil+K$ & bracket endpoints \\
$K$ & $\lfloor W/m'\rfloor+1$ & bracket depth \\
$J$ & $2K+2$ & maximal cell span in grid steps \\
$M_t,D_t,Q_t$ & $\max(|L-\mu_t|,|R-\mu_t|)$, $M_t/v_t$, $M_t^2/(2v_t)$ & band constants of term $t$ \\
$\mathrm{errC}_0$, $\mathrm{errE}_0$ & $\sum_t |a_t|\,2D_t$, $\sum_t|a_t|\,Q_t^2$ & value error constants \\
$\mathrm{errC}_1$, $\mathrm{errE}_1$ & $\sum_t|a_t|(2D_t^2+1/v_t)$, $\sum_t|a_t|D_tQ_t^2$ & slope error constants \\
$W$ & $\mathrm{errC}_0+\mathrm{errE}_0/(R-L)$ & error per grid step \\
$T_1,T_2,T_3$ & $(K+1)(R-L)/\varepsilon$,
  $(\mathrm{errC}_1(2K+2)(R-L)+\mathrm{errE}_1)/m'$,
  $W(R-L)/\beta$ & thresholds: $N$ exceeds all three \\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}[Error of the adaptive box]\label{lem:errors}
Let $\Bk$ be valid, $L<R$, $N\ge1$, $l\le r$ rational with
$\Icc{l,r}\subseteq\Icc{L,R}$, and $\xi\in\Icc{l,r}$. Then
\begin{align}
  \big|\big(V_{\Bk,N}(l,r)\big)^\pm-\F_\Bk(\xi)\big|
    &\le \mathrm{errC}_0\,(r-l)+\frac{\mathrm{errE}_0}{N},\label{eq:valerr}\\
  \big|\big(D_{\Bk,N}(l,r)\big)^\pm-\F_\Bk'(\xi)\big|
    &\le \mathrm{errC}_1\,(r-l)+\frac{\mathrm{errE}_1}{N}.\label{eq:slopeerr}
\end{align}
If $l=r$, the right side of \eqref{eq:valerr} may be replaced by
$\mathrm{errE}_0/N$. If $r-l=h=(R-L)/N$, then
$\mathrm{errC}_0h+\mathrm{errE}_0/N=Wh$ and
$\mathrm{errE}_0/N\le Wh$.
\end{lemma}

\begin{proof}
\emph{One term.} Let $t=(a,\mu,v)$ with $v>0$, put $y=\xi-\mu$, $A=l-\mu$,
$B=r-\mu$, $M=M_t$, $D=M/v$, $Q=M^2/(2v)$, and recall $p=p_t(l,r)$,
$q=q_t(l,r)$. By Lemma~\ref{lem:exponent}, $0\le p\le E:=y^2/(2v)\le q$.

We claim
\begin{equation}\label{eq:qpbounds}
  q\le Q,\qquad q-E\le D(r-l),\qquad E-p\le 2D(r-l).
\end{equation}
The first is $s_t^+=\max(A^2,B^2)\le M^2$. For the others note that
$s_t^+=\max(A^2,B^2)$ and $s_t^-=\min(A^2,AB,B^2)$. For $A\le y\le B$ and
$|A|,|B|\le M$, the elementary bounds
\[
  \max(A^2,B^2)-y^2\le 2M(B-A),
  \qquad
  y^2-s_t^-\le 2M(B-A)
\]
hold: for the first, $A^2-y^2\le|A-y|\,|A+y|\le 2M(y-A)$ and similarly
$B^2-y^2\le 2M(B-y)$, and the maximum of the two right sides is at most
$2M(B-A)$; for the second, if $AB\ge0$ then $s_t^-=\min(A^2,B^2)$ and
$y^2-s_t^-=\max(y^2-A^2,y^2-B^2)\le 2M(B-A)$, while if $AB<0$ then $s_t^-=AB$.
Put $U=\max\{|A|,|B|\}$; then $U\le M$, $U\le B-A$ because $B-A=|A|+|B|$ in
this case, and $|y|\le U$. Hence
$y^2-s_t^-=y^2-AB=y^2+|AB|\le 2U^2\le 2M(B-A)$.
Dividing by $2v>0$ gives
$q-E\le M(B-A)/v=D(r-l)$ and, since $\max(0,s_t^-)\ge s_t^-$,
$E-p=(y^2-\max(0,s_t^-))/(2v)\le (y^2-s_t^-)/(2v)\le M(B-A)/v=D(r-l)$. This
proves \eqref{eq:qpbounds}.

By Lemma~\ref{lem:sandwich}, the two endpoints of $\kappa_t(l,r;N)$ bracket $e^{-E}$:
the upper gap $\frac{1}{(1+p/N)^N}-e^{-E}$ is at most $p^2/N+(E-p)$, and the
lower gap $e^{-E}-(\max(0,1-q/N))^N$ is at most $q^2/N+(q-E)$. Using
\eqref{eq:qpbounds} and $p\le q\le Q$,
\[
  \begin{gathered}
  \text{upper gap}\le\frac{p^2}{N}+(E-p)\le\frac{Q^2}{N}+2D(r-l),\\
  \text{lower gap}\le\frac{q^2}{N}+(q-E)\le\frac{Q^2}{N}+D(r-l)\le\frac{Q^2}{N}+2D(r-l),
  \end{gathered}
\]
so each gap is at most $Q^2/N+2D(r-l)$. Multiplying by $|a|$,
summing over the book and using the definitions \eqref{eq:errconst} of
$\mathrm{errC}_0$, $\mathrm{errE}_0$ gives \eqref{eq:valerr}; if $l=r$ then
$r-l=0$ and the bound improves to $\mathrm{errE}_0/N$.

For the slope box, a general fact about products of intervals is convenient. If
$e\in\kappa$ and $X\in\kappa$ with $|X-e|\le\eta$, if $w\in W$ and $Y\in W$
with $|w|\le D$ and $|Y-w|\le\delta$, then
\[
  |aX Y-ae w|\le|a|\big(|X-e|\,|Y|+e\,|Y-w|\big)\le |a|\big(D\eta+\delta\big)
\]
since $e\le1$ and $|Y|\le D$: indeed $W=[(\mu-r)/v,(\mu-l)/v]$ and
$l,r\in\Icc{L,R}$ give $|(\mu-r)/v|\le M/v=D$ and $|(\mu-l)/v|\le D$. Here
$\eta\le 2D(r-l)+Q^2/N$ from the gaps just proved,
$\delta=(r-l)/v$ is the length of $[(\mu-r)/v,(\mu-l)/v]$, and $D=M/v$; hence
the $t$-th summand of $D_{\Bk,N}(l,r)$ differs from the term derivative
$a e^{-E}(\mu-\xi)/v$ by at most
\[
  |a|\left(D\left(2D(r-l)+\frac{Q^2}{N}\right)+\frac{r-l}{v}\right)
  =|a|\left(2D^2+\frac1v\right)(r-l)+|a|\,D\,\frac{Q^2}{N}.
\]
Summing over the book gives \eqref{eq:slopeerr}, using the definitions of
$\mathrm{errC}_1$ and $\mathrm{errE}_1$. The last two assertions follow from
$h=(R-L)/N$ and $W=\mathrm{errC}_0+\mathrm{errE}_0/(R-L)$.
\end{proof}

\subsection{The dyadic grid and the bracket geometry}

Fix a rational band $\Icc{L,R}$ with $L<R$, an integer $N\ge1$ and put
$h=(R-L)/N\in\Q$. For $t\in\{0,\dots,N\}$ let
\[
  dG(t)=L+\frac{t\,(R-L)}{N}=L+t h\in\Q ,
\]
so $dG(0)=L$, $dG(N)=R$ and $dG$ is strictly increasing in $t$. For real $z$ put
$u=(z-L)/h$ and, for an integer $K\ge1$,
\[
  dI(z)=\lfloor u\rfloor-K,\qquad dJ(z)=\lceil u\rceil+K,
\]
both taken as natural numbers in the situations where they are nonnegative.
A \emph{unit cell} is $(dG(t),dG(t+1),N,0)$ for $0\le t<N$; a \emph{bracket
cell} is $(dG(i),dG(j),N,1)$ for $0\le i<j\le N$.

\begin{lemma}[Bracket geometry]\label{lem:bracketgeom}
Let $L<R$, $N\ge1$, $K\ge1$, $\varepsilon>0$ with $(K+1)h<\varepsilon$, and let
$z\in\R$ satisfy $L<z-\varepsilon$ and $z+\varepsilon<R$. Then, with
$i=dI(z)$ and $j=dJ(z)$,
\[
  1\le i<j\le N,\qquad j-i\le 2K+2,
\]
and
\[
  Kh\le z-dG(i)\le (K+1)h,\qquad
  Kh\le dG(j)-z\le (K+1)h .
\]
\end{lemma}

\begin{proof}
Write $u=(z-L)/h$. The two hypotheses give
\[
  u>\frac{\varepsilon}{h}>K+1,
  \qquad
  u<N-\frac{\varepsilon}{h}<N-(K+1).
\]
Hence $\lfloor u\rfloor\ge K+1$ (an integer strictly exceeding $K$), so
$i=\lfloor u\rfloor-K\ge1$, and
$\lceil u\rceil<u+1<N-K$, so $j=\lceil u\rceil+K<N\le N$. Also
$j-i=\lceil u\rceil-\lfloor u\rfloor+2K\le 1+2K$ and $j>i$ because
$\lceil u\rceil\ge\lfloor u\rfloor$ and $K\ge1$.

For the distance to the left endpoint, $i=\lfloor u\rfloor-K$ gives
$i\le u-K$ and $i>u-K-1$; multiplying by $h$ and using
$z-L=uh$ gives $z-(K+1)h<dG(i)\le z-Kh$. The right endpoint is symmetric:
$j=\lceil u\rceil+K$ gives $u+K\le j<u+K+1$, hence
$z+Kh\le dG(j)<z+(K+1)h$.
\end{proof}

\begin{lemma}[Brackets are ordered]\label{lem:bracketorder}
Let $L<R$, $N\ge1$, $K\ge1$, $\varepsilon>0$ with $(K+1)h<\varepsilon$, and let
$z<z'$ be reals in $(L+\varepsilon,R-\varepsilon)$ with $2\varepsilon<z'-z$.
Then $dJ(z)\le dI(z')$.
\end{lemma}

\begin{proof}
Suppose not: $dI(z')<dJ(z)$. Since $dG$ is strictly increasing,
$dG(dI(z'))<dG(dJ(z))$. By Lemma~\ref{lem:bracketgeom},
\[
  z'-(K+1)h<dG(dI(z'))<dG(dJ(z))<z+(K+1)h,
\]
so $z'-z<2(K+1)h<2\varepsilon$, contradicting $2\varepsilon<z'-z$.
\end{proof}

\subsection{The two cell tests}

We now isolate the two local arguments that make the assembled partition pass.
The first concerns a cell that surrounds one zero.

\begin{lemma}[A bracket cell passes]\label{lem:bracketvtest}
Let $\Bk$ be valid, $L<R$, $N\ge1$, $K\ge1$, $z\in\R$, $\varepsilon>0$, $m>0$,
and $W=\mathrm{errW}(\Bk,L,R)\ge0$. Assume
\begin{enumerate}[label=(\alph*),itemsep=1pt,topsep=2pt]
\item $(K+1)h<\varepsilon$, $L<z-\varepsilon$ and $z+\varepsilon<R$;
\item for all $y$ with $|y-z|\le\varepsilon$, $\ m\le|\F_\Bk'(y)|$ and
      $\F_\Bk'(y)\,\F_\Bk'(z)>0$;
\item for all $x$ with $|x-z|\le\varepsilon$, $\ m|x-z|\le|\F_\Bk(x)|$, and
      $\F_\Bk(x)\F_\Bk'(z)<0$ for $x<z$, $\F_\Bk(x)\F_\Bk'(z)>0$ for $z<x$;
\item $W<Km$;
\item $\mathrm{errC}_1\,(2K+2)h+\mathrm{errE}_1/N<m$.
\end{enumerate}
Then, with $i=dI(z)$ and $j=dJ(z)$,
$\vtest\big(\Bk,(dG(i),dG(j),N,1)\big)=\mathrm{true}$.
\end{lemma}

\begin{proof}
Put $X_i=dG(i)$ and $X_j=dG(j)$. By Lemma~\ref{lem:bracketgeom},
$X_i<z<X_j$, both grid points lie within $(K+1)h<\varepsilon$ of $z$, and
$|X_i-z|,|X_j-z|\ge Kh$. Also $X_j-X_i\le (2K+2)h$.

\emph{Value boxes at the endpoints.} Applying \eqref{eq:valerr} to the point
cells $(X_i,X_i)$ and $(X_j,X_j)$ and using the point form,
\[
  \big|\big(V_{\Bk,N}(X,X)\big)^\pm-\F_\Bk(X)\big|\le \frac{\mathrm{errE}_0}{N}
  =Wh-\mathrm{errC}_0h\le Wh
\]
for $X\in\{X_i,X_j\}$, since $\mathrm{errC}_0\ge0$ and
$W=\mathrm{errC}_0+\mathrm{errE}_0/(R-L)$. On the other hand (c) gives
\[
  |\F_\Bk(X_i)|\ge m|X_i-z|\ge mKh>Wh,
  \qquad
  |\F_\Bk(X_j)|\ge mKh>Wh,
\]
using (d). Therefore both endpoints of each point box have the sign of the
corresponding value $\F_\Bk(X_i)$, respectively $\F_\Bk(X_j)$: the box at $X$
lies in $\Icc{\F_\Bk(X)-Wh,\F_\Bk(X)+Wh}$, which does not contain $0$.
By (c), $\F_\Bk(X_i)$ and $\F_\Bk(X_j)$ have opposite signs, because $X_i<z$
and $X_j>z$ and $\F_\Bk'(z)\ne0$ (the latter follows from (b) at $y=z$).
Hence the two point boxes are disjoint in sign: $\opp$ holds.

\emph{The slope box.} By \eqref{eq:slopeerr} on the bracket cell
$\Icc{X_i,X_j}$, every point of $D_{\Bk,N}(X_i,X_j)$ lies within
\[
  \mathrm{errC}_1\,(X_j-X_i)+\frac{\mathrm{errE}_1}{N}
  \le \mathrm{errC}_1\,(2K+2)h+\frac{\mathrm{errE}_1}{N}<m
\]
of $\F_\Bk'(X_i)$. By (b) at $X_i$ (which lies within $\varepsilon$ of $z$),
$|\F_\Bk'(X_i)|\ge m$, and by (b) also $\F_\Bk'(X_i)\ne0$. Hence the slope box
misses $0$: $\away$ holds. Together with $0<N$ this is
$\vtest=(\text{true})$.
\end{proof}

The second argument concerns a unit cell outside every bracket.

\begin{lemma}[A gap cell passes]\label{lem:gapvtest}
Let $\Bk$ be valid, $L<R$, $N\ge1$, $K\ge1$, $\varepsilon>0$, $m>0$,
$\beta>0$, $W=\mathrm{errW}(\Bk,L,R)$, and let $Z$ be a finite set of reals
contained in $\Icc{L,R}$ with $\F_\Bk$ vanishing on $Z$ and satisfying
\begin{enumerate}[label=(\alph*),itemsep=1pt,topsep=2pt]
\item $(K+1)h<\varepsilon$, $\ Wh<\beta$, $\ W<Km$;
\item for every $z\in Z$, $L<z-\varepsilon$ and $z+\varepsilon<R$;
\item for every $z\in Z$ and every $x$ with $|x-z|\le\varepsilon$,
      $\ m|x-z|\le|\F_\Bk(x)|$, $\F_\Bk(x)\F_\Bk'(z)<0$ for $x<z$, and
      $\F_\Bk(x)\F_\Bk'(z)>0$ for $z<x$;
\item for every $x\in\Icc{L,R}$ with $|x-z|\ge\varepsilon$ for all $z\in Z$,
      $\beta\le|\F_\Bk(x)|$.
\end{enumerate}
If $t<N$ satisfies: there is no $z\in Z$ with $dI(z)\le t<dJ(z)$, then
\[
  \vtest\big(\Bk,(dG(t),dG(t+1),N,0)\big)=\mathrm{true}.
\]
\end{lemma}

\begin{proof}
Put $x=dG(t)\in\Icc{L,R}$. By \eqref{eq:valerr} on the unit cell of width $h$,
every endpoint of $V_{\Bk,N}(dG(t),dG(t+1))$ lies within
$\mathrm{errC}_0 h+\mathrm{errE}_0/N=Wh$ of $\F_\Bk(x)$. It suffices to show
$|\F_\Bk(x)|>Wh$, since then the whole box is separated from $0$.

If $|x-z|\ge\varepsilon$ for every $z\in Z$, then $|\F_\Bk(x)|\ge\beta>Wh$
by (d) and (a). Otherwise there is $z\in Z$ with $|x-z|<\varepsilon$. We use
the assumption that $t$ is in no bracket interval. Since $t\ge0$ and
$dI(z)\ge1$ by Lemma~\ref{lem:bracketgeom}, either $t<dI(z)$ or
$t\ge dJ(z)$. In the first case Lemma~\ref{lem:bracketgeom} gives
$dG(t)<dG(dI(z))\le z-Kh$, so $|x-z|>Kh$. In the second case similarly
$x\ge dG(dJ(z))\ge z+Kh$, so $|x-z|\ge Kh$. In both cases (c) yields
$|\F_\Bk(x)|\ge m|x-z|\ge mKh>Wh$ by (a). Hence the box misses $0$ and
$\away$ holds (recall $N>0$). Note that $Z$ is allowed to be empty, in which
case only the first alternative occurs.
\end{proof}

\subsection{Assembling the partition}

For natural numbers $a\le b$ let $\mathrm{Unit}(a,b)$ be the list of unit cells
$(dG(t),dG(t+1),N,0)$ for $t=a,a+1,\dots,b-1$. For a list of pairs
$\mathrm{brs}=(i_1,j_1),\dots,(i_r,j_r)$ with
$0<i_1<j_1\le i_2<j_2\le\cdots\le N$ (allow equalities for adjacent brackets),
define
\[
  \mathrm{dCells}(0;\mathrm{brs})=
  \mathrm{Unit}(0,i_1)\frown \big[(dG(i_1),dG(j_1),N,1)\big]\frown
  \mathrm{Unit}(j_1,i_2)\frown\cdots\frown
  \mathrm{Unit}(j_r,N),
\]
where cells of the list are read in order and consecutive brackets may have no
unit cells between them. This is the list of Section~\ref{sec:defs} specialised
to a dyadic grid; the formal name is \texttt{dCells}.

\begin{lemma}[Assembly]\label{lem:assemble}
Let $\Bk$ be valid, $L<R$, $N\ge1$, $K\ge1$, and let
$\mathrm{brs}=((i_1,j_1),\dots,(i_r,j_r))$ be a list of pairs with
$i_k<j_k\le N$, $j_k\le i_k+2K+2$ and $j_k\le i_{k+1}$ for all $k$. Suppose
that every bracket cell $(dG(i_k),dG(j_k),N,1)$ passes $\vtest$, and that every
unit cell $(dG(t),dG(t+1),N,0)$ with $t$ outside all intervals
$\{i_k,\dots,j_k-1\}$ — in particular every unit cell occurring in
$\mathrm{dCells}(0;\mathrm{brs})$ — passes $\vtest$. Then
\[
  \vcheck\big(\Bk,L,R,\mathrm{dCells}(0;\mathrm{brs})\big)=\mathrm{true},
\]
and every cell $c$ of the list has $c.N=N$ and admits natural numbers
$i<j$ with $j\le i+2K+2$, $j\le N$, $c.l=dG(i)$ and $c.r=dG(j)$.
\end{lemma}

\begin{proof}
\emph{Chain.} By induction on the bracket list, using that $\mathrm{Unit}(a,b)$
is a chain from $dG(a)$ to $dG(b)$: each cell of the unit list satisfies
$dG(t)<dG(t+1)$ because $h>0$, and the last right endpoint is $dG(b)$; the
bracket cell continues from $dG(i_k)$ to $dG(j_k)$ and $dG(i_k)<dG(j_k)$.
Since $dG(0)=L$ and $dG(N)=R$, the concatenation is a chain from $L$ to $R$.
This is the content of \texttt{Helper\_vchain\_cells}.

\emph{All tests pass.} Bracket cells pass by hypothesis. A unit cell occurring
in $\mathrm{dCells}(0;\mathrm{brs})$ lies in one of the stretches
$[0,i_1)$, $[j_k,i_{k+1})$ or $[j_r,N)$; because the pairs are ordered
($j_k\le i_{k+1}$), its index $t$ is not in any bracket interval
$\{i_k,\dots,j_k-1\}$, so it passes by hypothesis. This is
\texttt{Helper\_dCells\_all}.

\emph{Cell shape.} A unit cell has span $1\le 2K+2$; a bracket cell has span
$j_k-i_k\le 2K+2$; all cells carry $N$, and their endpoints are $dG$ of their
indices. This is \texttt{Helper\_dCells\_index}.
\end{proof}

\subsection{The dyadic existence theorem}

We first record the margin data that the simple-zero hypothesis provides.

\begin{lemma}[Global margins]\label{lem:margins}
Let $\Bk$ be valid, $L<R$, $\F_\Bk(L)\ne0$, $\F_\Bk(R)\ne0$, and suppose every
zero of $\F_\Bk$ in $\Icc{L,R}$ is simple. Then there exist a finite set
$Z\subset\Icc{L,R}$ and reals $\varepsilon>0$, $m>0$, $\beta>0$ such that
the following hold.
\begin{enumerate}[label=(\roman*),itemsep=1pt,topsep=2pt]
\item $z\in Z\iff z\in\Icc{L,R}$ and $\F_\Bk(z)=0$;
\item $L<z-\varepsilon$ and $z+\varepsilon<R$ for every $z\in Z$;
\item $2\varepsilon<|z-z'|$ for distinct $z,z'\in Z$;
\item for every $z\in Z$ and every $y$ with $|y-z|\le\varepsilon$:
      $m\le|\F_\Bk'(y)|$ and $\F_\Bk'(y)\F_\Bk'(z)>0$;
\item for every $z\in Z$ and every $x$ with $|x-z|\le\varepsilon$:
      $m|x-z|\le|\F_\Bk(x)|$, and $\F_\Bk(x)\F_\Bk'(z)<0$ for $x<z$ while
      $\F_\Bk(x)\F_\Bk'(z)>0$ for $z<x$;
\item for every $x\in\Icc{L,R}$ with $|x-z|\ge\varepsilon$ for all $z\in Z$:
      $\beta\le|\F_\Bk(x)|$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $f=\F_\Bk$; $f$ is $C^\infty$ by Lemma~\ref{lem:smooth}.

\emph{Finiteness.} At each zero $z$ of $f$, $f'(z)\ne0$; since $f'$ is
continuous, there is $\delta_z>0$ with $f'(y)\ne0$ for $|y-z|<\delta_z$
(\texttt{Helper\_root\_isolate}). Two distinct zeros cannot lie in the same
such ball of radius $\delta_z$, because Rolle's theorem between them would
produce a zero of $f'$ in the ball (\texttt{Helper\_rolle\_unique}). The zero
set is a closed subset of the compact interval $\Icc{L,R}$ (as $f$ is
continuous), so the open cover by the balls $\{|y-z|<\delta_z\}$ has a finite
subcover, and only finitely many zeros exist (\texttt{Helper\_root\_finite}).
Let $Z$ be the finite set of all zeros in $\Icc{L,R}$.

\emph{Interiority.} No zero equals $L$ or $R$ since $f(L)f(R)\ne0$; by
compactness of $Z$ as a finite set, there is $\varepsilon_1>0$ with
$L<z-\varepsilon_1$ and $z+\varepsilon_1<R$ for all $z\in Z$ (if $Z$ is empty,
take $\varepsilon_1=1$).
Moreover $Z$ is finite, so distinct zeros are separated by a positive minimum
$\sigma=\min_{z\ne z'\in Z}|z-z'|>0$; if $Z$ is empty or a singleton any
$\sigma>0$ will do.

\emph{Derivative margins.} At each zero $z$, $f'(z)\ne0$. By continuity of
$f'$, there is $\rho_z>0$ such that $|f'(y)-f'(z)|<|f'(z)|/2$ whenever
$|y-z|<\rho_z$; then $|f'(y)|>|f'(z)|/2$ and $f'(y)f'(z)>0$ on that ball
(\texttt{Helper\_deriv\_local}). Let
$\rho=\min_z\min(\rho_z/2,(z-L)/2,(R-z)/2)>0$, with $\rho=1$ when $Z$ is
empty; then $\rho\le\rho_z/2<\rho_z$ for every $z\in Z$.
Since $Z$ is finite, $m_0=\min_{z\in Z}|f'(z)|/2>0$ (take $m_0=1$ if $Z$ is
empty). Then $m_0\le|f'(y)|$ and $f'(y)f'(z)>0$ for $|y-z|\le\rho$.

\emph{Value growth.} Let $|x-z|\le\rho$. If $x=z$, the inequality
$m_0|x-z|\le|f(x)|$ is trivial and the two sign assertions are vacuous. If
$x\ne z$, the mean value theorem on the interval between $z$ and $x$ gives
$f(x)=f'(c)(x-z)$ for some $c$ strictly between $z$ and $x$; the sign of
$f'(c)$ is the sign of $f'(z)$ and $|f'(c)|\ge m_0$. Thus $m_0|x-z|\le|f(x)|$
and the signs are as stated in (v).

\emph{Away from the zeros.} Let $\varepsilon=\min(\varepsilon_1,\rho,\sigma/3)$.
The set $K=\{x\in\Icc{L,R}:\ |x-z|\ge\varepsilon\ \forall z\in Z\}$ is closed
and nonempty: it contains $L$, because $\varepsilon\le\rho\le(z-L)/2$ for every
$z\in Z$, so $|L-z|=z-L\ge2\varepsilon$. The
continuous function $|f|$ attains a minimum on $K$ at some $x_0$, and
$f(x_0)\ne0$ because $x_0\notin Z$; set $\beta=|f(x_0)|>0$. Finally
$2\varepsilon<|z-z'|$ holds by $\varepsilon\le\sigma/3$. This is the
construction of \texttt{Helper\_global\_margins}, with $m=m_0$.
\end{proof}

\begin{theorem}[Dyadic existence]\label{thm:dyadic}
Assemble the statements of Theorem~\ref{thm:main}: let $\Bk$ be valid and let $L<R$ be rationals with $\F_\Bk(L)\ne0$, $\F_\Bk(R)\ne0$, and every zero of $\F_\Bk$ in $\Icc{L,R}$ simple. Then there are natural numbers $k_0$ and $J\ge1$ such that for every $k\ge k_0$ there exist finite lists $\Cs,\mathit{out}$ of adaptive cells with $\vrun(\Bk,L,R,\Cs)=\mathrm{some}(\mathit{out})$, and every $c\in\Cs$ has $c.N=2^k$ and admits $i<j$ with $j\le i+J$, $j\le2^k$, $c.l=L+i(R-L)/2^k$ and $c.r=L+j(R-L)/2^k$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:dyadic}]
Let $Z,\varepsilon,m,\beta$ be as in Lemma~\ref{lem:margins}, and let
$W=\mathrm{errW}(\Bk,L,R)\ge0$ (\texttt{Helper\_errW\_nonneg}). Put
$m'=m$ if $Z\ne\emptyset$ and $m'=1$ otherwise; then $m'>0$ and the bounds of
Lemma~\ref{lem:margins}(iv)--(v) hold with $m'$ in place of $m$ (vacuously when
$Z=\emptyset$). Choose
\[
  K=\Big\lfloor\frac{W}{m'}\Big\rfloor+1\ge1,\qquad J=2K+2\ge1 .
\]
Then $W<Km'$. Let $S=R-L>0$ and define
\[
  T_1=\frac{(K+1)S}{\varepsilon},\qquad
  T_2=\frac{\mathrm{errC}_1\,(2K+2)S+\mathrm{errE}_1}{m'},\qquad
  T_3=\frac{WS}{\beta}.
\]
By the Archimedean property there is $k_0\ge1$ with $2^{k_0}>\max(T_1,T_2,T_3)$
(\texttt{Helper\_exists\_k0}); then the same holds for every $k\ge k_0$.

Fix $k\ge k_0$ and put $N=2^k\ge1$, $h=S/N$. The three threshold inequalities
give, respectively,
\[
  (K+1)h<\varepsilon,\qquad
  \mathrm{errC}_1\,(2K+2)h+\frac{\mathrm{errE}_1}{N}<m',\qquad
  Wh<\beta,
\]
using the elementary rearrangements of \texttt{Helper\_gap\_conv} and
\texttt{Helper\_slope\_conv}. Also $W<Km'$ by construction.

Order the elements of $Z$ increasingly as $z_1<\dots<z_r$ and put
$(i_s,j_s)=(dI(z_s),dJ(z_s))$. By Lemma~\ref{lem:bracketgeom} each pair
satisfies $1\le i_s<j_s\le N$ and $j_s-i_s\le 2K+2$. By
Lemma~\ref{lem:bracketorder} and the separation $2\varepsilon<|z_s-z_{s+1}|$,
the pairs are ordered: $j_s\le i_{s+1}$. By Lemma~\ref{lem:bracketvtest}
applied at each $z_s$ (with $\varepsilon$, $m'$, $\beta$, $W$ satisfying
Lemma~\ref{lem:margins}(ii)--(v) and the three inequalities above), every
bracket cell passes $\vtest$. Now let $t<N$ be the index of a unit cell; if
$t$ is in no bracket interval, Lemma~\ref{lem:gapvtest} with $Z=Z$ gives
$\away$ on the value box of that cell. Hence all hypotheses of
Lemma~\ref{lem:assemble} hold for
$\mathrm{brs}=((i_1,j_1),\dots,(i_r,j_r))$, so
\[
  \Cs=\mathrm{dCells}(0;\mathrm{brs}),\qquad \mathit{out}=\vhits(\Cs)
\]
satisfy $\vcheck(\Bk,L,R,\Cs)=\mathrm{true}$, hence
$\vrun(\Bk,L,R,\Cs)=\mathrm{some}(\mathit{out})$, and every $c\in\Cs$ has
$c.N=N=2^k$ and endpoints $dG(i),dG(j)$ with $i<j$, $j\le i+J$ and $j\le N$.
Since $dG(t)=L+t(R-L)/N$, this is exactly the assertion.
\end{proof}

\begin{remark}\label{rem:empty}
When $Z=\emptyset$ the argument simplifies: there are no brackets, the list
$\mathrm{dCells}$ consists of the $N$ unit cells, and the gap lemma uses only the
floor $\beta$; $m'=1$ enters $T_2$ but $T_2$ is then irrelevant to the proof.
\end{remark}

\begin{remark}
The proof actually shows a little more than the statement: the bracket for a
zero $z$ is placed deterministically by the floor/ceiling rule with depth $K$,
and the resolution threshold is the maximum of three explicit ratios. What is
not explicit is the margin data: $\varepsilon$ depends on the separation of
zeros and on the radius of the local neighborhood where $f'\ne0$, $m$ on the
values $|f'(z)|$, and $\beta$ on the minimum of $|f|$ on the complement of
their neighborhoods. Those are finite, nonconstructive data; the formal proof
obtains them from compactness. No claim about an effective search is made.
\end{remark}
\section{Saturation and the unused allowance}\label{sec:saturation}

\subsection{From term books to density books}

Recall from Definitions~\ref{def:keys} and \ref{def:density} the key list
$\mathrm{keys}(\Bk)$, the key masses $\mathrm{massAt}(\Bk,p)$, the density book
$v_3(\Bk)$ and the predicate $\mathrm{Reduced}$.

\begin{theorem}[Key density book represents the mixture]\label{thm:v3eq}
Let $\Bk$ be a valid book and $x\in\R$. Then
\[
  G_{v_3(\Bk)}(x)=\F_\Bk(x).
\]
\end{theorem}

\begin{proof}
Write $p_i=(\mu^{(i)},v^{(i)})$ for the $i$-th key of $\Bk$. By definition
$b_i=\mathrm{massAt}(\Bk,p_i)\sqrt{2\pi v^{(i)}}$ with $v^{(i)}>0$ (validity),
and
\[
  b_i\,p(v^{(i)})(x-\mu^{(i)})
  =\mathrm{massAt}(\Bk,p_i)\sqrt{2\pi v^{(i)}}\,
   \frac{e^{-(x-\mu^{(i)})^2/(2v^{(i)})}}{\sqrt{2\pi v^{(i)}}}
  =\mathrm{massAt}(\Bk,p_i)\,e^{-(x-\mu^{(i)})^2/(2v^{(i)})}.
\]
Summing over $i$ and regrouping the list sum $\F_\Bk(x)$ by key gives the
identity: each term $t$ belongs to the key $(\mu_t,v_t)$, and
$\mathrm{massAt}(\Bk,p)$ is the sum of the coefficients in that fibre (this is
\texttt{Helper\_massAt\_eq} and the regrouping in \texttt{Lemmas.V3BookEq}).
\end{proof}

\begin{theorem}[Reducedness]\label{thm:v3red}
Let $\Bk$ be valid, nonempty, and suppose every key mass is nonzero:
$\mathrm{massAt}(\Bk,p)\ne0$ for all $p\in\mathrm{keys}(\Bk)$. Then
$v_3(\Bk)$ is a reduced density book.
\end{theorem}

\begin{proof}
The number of keys is positive because $\Bk\ne\emptyset$ (a nonempty list has at
least one key). For every key $p=(\mu,v)$, $v>0$ by validity. The coefficient
$b=\mathrm{massAt}(\Bk,p)\sqrt{2\pi v}$ is nonzero because both factors are
nonzero: the mass by hypothesis, the square root because $2\pi v>0$. Finally,
the pairs $(\mu^{(i)},v^{(i)})$ are pairwise distinct because $\mathrm{keys}(\Bk)$
is a deduplication of the list of pairs $(\mu_t,v_t)$ and so has no
repetitions; the map $i\mapsto(\mu^{(i)},v^{(i)})$ is injective.
\end{proof}

\begin{theorem}[Zero-count bound]\label{thm:zerocount}
Let $\Bk$ be valid and nonempty with all key masses nonzero. Then the zero set
of $\F_\Bk$ is finite and has cardinality at most
$\mathrm{refined}(v_3(\Bk))$.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:v3red}, $\Bk_3:=v_3(\Bk)$ is reduced, so
Theorem~\ref{thm:widthlayer} applies: the zero set of $G_{\Bk_3}$ is finite
and the sum of the orders of vanishing of $G_{\Bk_3}$ at its zeros is at most
$\mathrm{refined}(\Bk_3)$. By Theorem~\ref{thm:v3eq}, $G_{\Bk_3}=\F_\Bk$; at
each zero the order of vanishing is at least $1$, so the number of distinct
zeros is at most the sum of the orders. This is the formal argument of
\texttt{v3\_zeros\_bound}.
\end{proof}

\subsection{Global saturation}

\begin{theorem}[Global saturation]\label{thm:global}
Let $\Bk$ be valid and nonempty with all key masses nonzero, let
$L,R$ be rationals, and let $\Cs,\mathit{out}$ be finite lists of adaptive cells
with $\vrun(\Bk,L,R,\Cs)=\mathrm{some}(\mathit{out})$. Put
$C=\mathrm{refined}(v_3(\Bk))$ and suppose $|\mathit{out}|=C$. Then there is an
injective map $z\colon\{1,\dots,C\}\to\R$ such that $\F_\Bk(z_i)=0$ and
$\F_\Bk'(z_i)\ne0$ for every $i$, and such that for every $x\in\R$,
\[
  \F_\Bk(x)=0 \iff x=z_i\ \text{for some }i .
\]
\end{theorem}

\begin{proof}
Write $f=\F_\Bk$. By Theorem~\ref{thm:vrunsound}, $\Complete(f,L,R,\Cs^\square,\mathit{out}^\square)$
holds and $\mathit{out}^\square=\hits(\Cs^\square)$ is the list of flagged
cells. Since $|\mathit{out}|=C$, enumerate $\mathit{out}=(c_1,\dots,c_C)$ and
let $J_i=\Closed(c_i)$ for the ordinary cell $c_i$ obtained by dropping $N$.

\emph{Existence of ordered simple zeros.} Each $c_i$ is flagged, so
$\Correct(f,c_i)$ supplies a zero $z_i\in\Ioo{l_i,r_i}$ with $f'(z_i)\ne0$;
fix one such $z_i$. The list $\Cs$ is pairwise ordered by
Lemma~\ref{lem:tiling}(b), and any sublist (in particular $\mathit{out}$)
inherits the ordering: for $i<j$ one has $r_i\le l_j$, hence
$z_i<r_i\le l_j<z_j$. Thus $i\mapsto z_i$ is strictly increasing and in
particular injective, and all $z_i$ are zeros of $f$ with nonzero derivative.

\emph{No other zeros.} By Theorem~\ref{thm:zerocount} the zero set of $f$ is
finite with cardinality at most $\mathrm{refined}(v_3(\Bk))=C$. It contains the
$C$ distinct points $z_1,\dots,z_C$; hence it equals $\{z_1,\dots,z_C\}$. In
particular every real zero of $f$ is one of the $z_i$, which is the stated
equivalence.
\end{proof}

The proof uses the width-layer bound only for the cardinality of the zero set;
it does not claim that the count is attained for every book. The next example
shows that it need not be.

\subsection{The unused allowance}

Let $\mathrm{AB}$ be the density book of size $2$
\[
  \mu_{\mathrm{AB}}=(0,0),\qquad v_{\mathrm{AB}}=(9,4),\qquad
  b_{\mathrm{AB}}=(-2,1),
\]
and let $\mathrm{ABC}$ be the density book of size $3$
\[
  \mu_{\mathrm{ABC}}=(0,0,0),\qquad v_{\mathrm{ABC}}=(9,4,3),\qquad
  b_{\mathrm{ABC}}=(-2,1,1).
\]
These are \texttt{rem42AB} and \texttt{rem42ABC} in the formal development. The
three-term book is obtained from the two-term one by adding a bump of variance
$3$ and coefficient $+1$ at the same centre.

Using $p(v)(x)=e^{-x^2/(2v)}/\sqrt{2\pi v}$ and clearing the common factor
$e^{-x^2/18}/\sqrt{2\pi}$, the two mixtures are
\begin{align}
  G_{\mathrm{AB}}(x)&=\frac{e^{-x^2/18}}{\sqrt{2\pi}}
    \left(-\frac23+\frac12 e^{-5x^2/72}\right),\label{eq:GAB}\\
  G_{\mathrm{ABC}}(x)&=\frac{e^{-x^2/18}}{\sqrt{2\pi}}
    \left(-\frac23+\frac12 e^{-5x^2/72}+\frac1{\sqrt3}e^{-x^2/9}\right).\label{eq:GABC}
\end{align}
(These are the exact identities \texttt{Helper\_G\_AB} and
\texttt{Helper\_G\_ABC}.) Both books have the same widest variance $9$ (one
index), hence the same $V=0$, and their difference sits in the narrower layers
$4$ and $3$.

\begin{table}[t]
\centering
\small
\caption{The arithmetic of the unused allowance. Both books are reduced and
both have refined bound $2$. The two-term book has no zeros, so its
$D(4)$-allowance is unused; adding the variance-$3$ bump leaves the refined
bound unchanged and creates two zeros. The table summarizes the proof and its
helper calculations: the rows $\mathrm{wide}$, $V$, $\mathrm{lower}$, $H(4,0)$
and $D(4)$ are intermediate evaluations, and the exact radical value shown for
$H_{\mathrm{ABC}}(3,0)$ is a helper computation (the exported theorem states
only its sign). Among the conclusions of Theorem~\ref{thm:unused} are the
negativity of $G_{\mathrm{AB}}$, $H_{\mathrm{ABC}}(3,0)>0$, $D_{\mathrm{ABC}}(3)=0$, and
$\mathrm{refined}(\mathrm{AB})=\mathrm{refined}(\mathrm{ABC})=2$; the exact
count and simplicity of the two zeros in the last row are
Corollary~\ref{cor:sharp}.}
\label{tab:unused}
\begin{tabular}{@{}l l l@{}}
\toprule
Quantity & $\mathrm{AB}$ & $\mathrm{ABC}$ \\
\midrule
$\mathrm{wide}$ & $\{0\}$ & $\{0\}$ \\
$V$ & $0$ & $0$ \\
$\mathrm{lower}$ & $\{4\}$ & $\{4,3\}$ \\
$H(4,0)$ & $-2p(5)(0)<0$ & $-2p(5)(0)<0$ \\
$D(4)$ & $1$ & $1$ \\
$H(3,0)$ & -- & $\frac{1}{\sqrt{2\pi}}\big(1-\frac{2}{\sqrt6}\big)>0$ \\
$D(3)$ & -- & $0$ \\
\midrule
$\mathrm{refined}$ & $2$ & $2$ \\
zeros on $\R$ & $0$ & $2$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[Unused allowance]\label{thm:unused}
Both $\mathrm{AB}$ and $\mathrm{ABC}$ are reduced; $G_{\mathrm{AB}}(x)<0$ for
all real $x$; $H_{\mathrm{ABC}}(3,0)>0$; $D_{\mathrm{ABC}}(3)=0$;
$\mathrm{refined}(\mathrm{AB})=\mathrm{refined}(\mathrm{ABC})=2$; and there
exist reals $x_1<0<x_2$ with $G_{\mathrm{ABC}}(x_1)=G_{\mathrm{ABC}}(x_2)=0$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:unused}]
\emph{Reducedness.} Both books have $n>0$, all variances positive, all
coefficients nonzero, and the pairs $(0,9),(0,4)$ respectively
$(0,9),(0,4),(0,3)$ are distinct because the variances are.

\emph{The two-term book is negative.} By \eqref{eq:GAB} and
$e^{-5x^2/72}\le 1$,
\[
  -\frac23+\frac12 e^{-5x^2/72}\le-\frac23+\frac12=-\frac16<0,
\]
so $G_{\mathrm{AB}}(x)<0$ for every $x$.

\emph{The counts.} In both books the widest variance $9$ occurs once, so
$\mathrm{wide}=\{0\}$ and $V=0$. The variances strictly below the maximum are
$\mathrm{lower}(\mathrm{AB})=\{4\}$ and
$\mathrm{lower}(\mathrm{ABC})=\{4,3\}$.
For $t=4$, only the variance-$9$ term contributes to $H$, so
\[
  H_{\mathrm{AB}}(4,0)=H_{\mathrm{ABC}}(4,0)=-2\,p(5)(0)<0;
\]
the variance-$4$ coefficient is $+1$, so $b\,H(4,0)<0$ and $D(4)=1$ in both
books. For $t=3$ in the three-term book, the contributing terms are the
variance-$9$ and variance-$4$ bumps, and
\[
  H_{\mathrm{ABC}}(3,0)=-2\,p(6)(0)+p(1)(0)
  =\frac{1}{\sqrt{2\pi}}\Big(-\frac{2}{\sqrt6}+1\Big)>0,
\]
because $\sqrt6>2$; the only variance-$3$ term has coefficient $+1$, so
$b\,H_{\mathrm{ABC}}(3,0)>0$ and $D_{\mathrm{ABC}}(3)=0$. Therefore
\[
  \mathrm{refined}(\mathrm{AB})=0+2\cdot1=2,
  \qquad
  \mathrm{refined}(\mathrm{ABC})=0+2(1+0)=2 .
\]

\emph{Two roots for the three-term book.} From \eqref{eq:GABC} evaluated at
$x=0$,
\[
  G_{\mathrm{ABC}}(0)=\frac{1}{\sqrt{2\pi}}
  \Big(-\frac23+\frac12+\frac1{\sqrt3}\Big)
  =\frac{1}{\sqrt{2\pi}}\Big(\frac1{\sqrt3}-\frac16\Big)>0,
\]
and at $x=4$ one has $G_{\mathrm{ABC}}(4)<0$. For the latter, use $e^{-t}\le(1+t)^{-1}$ for
$t\ge0$ at $t=10/9$ and $t=16/9$:
$e^{-5\cdot16/72}\le 9/19$ and $e^{-16/9}\le 9/25$, while
$1/\sqrt3<2/3$ because $\sqrt3>3/2$; hence the bracket in \eqref{eq:GABC} at
$x=4$ is at most
\[
  -\frac23+\frac12\cdot\frac{9}{19}+\frac23\cdot\frac{9}{25}
  =-\frac{541}{2850}<0 .
\]
Since $G_{\mathrm{ABC}}$ is continuous, the intermediate value theorem on $\Icc{0,4}$ gives
$x_2\in(0,4)$ with $G_{\mathrm{ABC}}(x_2)=0$. Finally $G_{\mathrm{ABC}}$ is even: all exponents in
\eqref{eq:GABC} depend on $x^2$ only, so $G_{\mathrm{ABC}}(-x)=G_{\mathrm{ABC}}(x)$; hence
$x_1=-x_2<0$ is also a zero. This proves the theorem.
\end{proof}

\begin{corollary}[Sharpness for $\mathrm{ABC}$, failure for $\mathrm{AB}$]
\label{cor:sharp}
The zero set of $G_{\mathrm{ABC}}$ is exactly a two-element set $\{x_1,x_2\}$
with $x_1<0<x_2$ (numerically $x_2\approx 2.3013$), and both zeros are simple;
the zero set of $G_{\mathrm{AB}}$ is empty. Consequently
$\mathrm{refined}$ is attained for $\mathrm{ABC}$ and strictly exceeds the
zero count for $\mathrm{AB}$.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:unused} supplies two distinct zeros of $G_{\mathrm{ABC}}$.
Theorem~\ref{thm:widthlayer} applies directly to the reduced density book
$\mathrm{ABC}$ (its hypotheses are those of Definition~\ref{def:refined}, not a
key book of rational terms): the sum of the orders of vanishing of its zeros is
at most $\mathrm{refined}(\mathrm{ABC})=2$. A sum of positive integers over at
least two distinct zeros is at least their number, so there are exactly two
zeros and each has order $1$, that is, is simple. (Theorem~\ref{thm:zerocount}
is a statement about key books and gives only the number of distinct zeros; it
is not used here.) For $\mathrm{AB}$, $G_{\mathrm{AB}}<0$ everywhere by
Theorem~\ref{thm:unused}. This corollary combines formal statements of the Lean
tree by elementary arithmetic and is not itself one of the top-level formal
statements of Appendix~\ref{app:statements}; in particular simplicity of the
two zeros is not part of the content of Theorem~\ref{thm:unused}.
\end{proof}

The example explains the name: at $t=4$ the three-term book has the same
allowance $D(4)=1$ as the two-term book because $H(4,\cdot)$ only sees terms of
variance strictly greater than $4$, namely the variance-$9$ term. In
$\mathrm{AB}$ this allowance is unused: the sum of the two terms stays below
zero. Adding the variance-$3$ bump of coefficient $+1$ does not change
$D(4)$, does not create a $D(3)$ term (its coefficient agrees in sign with
$H(3,0)$), and yet lifts the value at the origin above zero, turning the unused
allowance into two actual zeros. Conversely, for the two-term book no accepted
partition can saturate the count: if a band contained no zeros and a
certificate for it were accepted, all its cells would be unflagged, so
$|\mathit{out}|=0\ne2$ and the hypothesis of Theorem~\ref{thm:global} fails.
Strictly, $\mathrm{AB}$ is a density book; multiplying $G_{\mathrm{AB}}$ by the
positive constant $\sqrt{2\pi}$ gives the rational term book
$((-2/3,0,9),(1/2,0,4))$, with the same zero set and refined count, so the
reference to partitions of $\mathrm{AB}$ is shorthand for this representation.

The reader should keep the logical direction straight: $\mathrm{refined}$ is an
upper bound derived by a variance-layer induction, not a predicted count. The
unused allowance is a feature of the induction (an allowance is granted before
one knows whether the wider terms will realize it), and the example shows that
it cannot be removed.
\section{Formal verification}\label{sec:verification}

The paper accompanies a Lean~4 \cite{lean4} development over mathlib
\cite{mathlib}, built with Lean toolchain \texttt{leanprover/lean4:v4.35.0}
and mathlib revision \texttt{56a00585}. Logically, the tree has two sides: the
specification \texttt{Challenge.lean} (268 lines), which fixes the 19 statements
and contains nothing else, and the development that proves them. The Lake
configuration declares three libraries: \texttt{Challenge} (the specification
file), \texttt{Lemmas} (the modules under \texttt{src/Lemmas}), and
\texttt{Main} (the root modules \texttt{src/Main.lean} and
\texttt{src/Statements.lean}, the latter a one-line \texttt{import Mathlib}).
The development does not import the specification: the definitions are repeated
in \texttt{Lemmas/Defs.lean} and each statement is proved about those
definitions. The transitive import closure of \texttt{src/Main.lean} consists of
the root (20 lines, 19 imports) and 36 modules under \texttt{src/Lemmas}, 5667
lines in all; two modules of the \texttt{Lemmas} library, the comment-only
\texttt{Lemmas.Init} and the earlier, unused \texttt{Lemmas.TailTest} (37
lines), lie outside that closure but are compiled by the default build. The 19
\texttt{sorry} placeholders of \texttt{Challenge.lean} are the statements
themselves, not gaps in an argument.

\smallskip\noindent\textbf{What is proved.}\ All 19 top-level statements of
\texttt{Challenge.lean} are proved. Table~\ref{tab:statements} lists them with
their modules and line counts; Table~\ref{tab:modules} gives the full closure.
The table is the exact list of 19 exported theorems.

\begin{table}[t]
\centering
\footnotesize
\renewcommand{\arraystretch}{0.95}
\caption{The 19 exported theorems, their names in the Lean development, the
modules in which they are proved, and the physical line counts of those
modules. The line count includes auxiliary lemmas in the same module.}
\label{tab:statements}
\begin{tabular}{@{}l l l r@{}}
\toprule
Statement in this paper & Lean name & Module & Lines \\
\midrule
Theorem~\ref{thm:enclose} & \texttt{SQ6.encloseN} & \texttt{Lemmas.EncloseN} & 354 \\
Proposition~\ref{prop:tailpositive} & \texttt{SQ6.tail\_positive} & \texttt{Lemmas.TailPositive} & 42 \\
Proposition~\ref{prop:tailtest} & \texttt{SQ6.tailtest\_79} & \texttt{Lemmas.TailTest79} & 12 \\
Proposition~\ref{prop:tailtest} & \texttt{SQ6.tailtest\_64\_fails} & \texttt{Lemmas.TailTest64} & 12 \\
Theorem~\ref{thm:robust} & \texttt{SQ6.robust\_term} & \texttt{Lemmas.RobustTerm} & 23 \\
Theorem~\ref{thm:variance} & \texttt{SQ6.variance\_max} & \texttt{Lemmas.VarianceMax} & 168 \\
Proposition~\ref{prop:material} & \texttt{SQ6.material} & \texttt{Lemmas.Material} & 21 \\
Theorem~\ref{thm:vrunsound} & \texttt{SQ6.vrun\_sound} & \texttt{Lemmas.VrunSound} & 298 \\
Theorem~\ref{thm:partialledger} & \texttt{SQ6.partial\_ledger} & \texttt{Lemmas.PartialLedger} & 44 \\
Proposition~\ref{prop:gexbridge} & \texttt{SQ6.gex\_bridge} & \texttt{Lemmas.GexBridge} & 36 \\
Proposition~\ref{prop:gexzero} & \texttt{SQ6.gex\_zero\_iff} & \texttt{Lemmas.GexZero} & 20 \\
Theorem~\ref{thm:cluster} & \texttt{SQ6.cluster} & \texttt{Lemmas.Cluster} & 246 \\
Theorem~\ref{thm:centered} & \texttt{SQ6.centered} & \texttt{Lemmas.Centered} & 86 \\
Corollary~\ref{cor:shrink} & \texttt{SQ6.shrink} & \texttt{Lemmas.Shrink} & 36 \\
Theorem~\ref{thm:dyadic} & \texttt{SQ6.dyadic\_cert\_exists} & \texttt{Lemmas.DyadicCert} & 213 \\
Theorem~\ref{thm:v3eq} & \texttt{SQ6.v3book\_eq} & \texttt{Lemmas.V3BookEq} & 142 \\
Theorem~\ref{thm:v3red} & \texttt{SQ6.v3book\_reduced} & \texttt{Lemmas.V3BookReduced} & 66 \\
Theorem~\ref{thm:global} & \texttt{SQ6.global\_complete} & \texttt{Lemmas.GlobalComplete} & 94 \\
Theorem~\ref{thm:unused} & \texttt{SQ6.remark42\_unused\_allowance} & \texttt{Lemmas.Remark42} & 409 \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]
\centering
\footnotesize
\renewcommand{\arraystretch}{0.95}
\caption{The transitive import closure of \texttt{src/Main.lean}: 36 modules
under \texttt{src/Lemmas} plus the root. Line counts are physical lines. Files
outside this closure (the scratch copies under \texttt{src/Work}, the unused
earlier \texttt{Lemmas.TailTest}, the one-line \texttt{Statements} module and
the comment-only \texttt{Lemmas.Init}) are not used in the proofs of the 19
targets.}
\label{tab:modules}
\begin{tabular}{@{}l r@{\hspace{1.6em}}l r@{}}
\toprule
Module & Lines & Module & Lines \\
\midrule
\texttt{Lemmas.Defs} & 171 & \texttt{Lemmas.DyadicGrid} & 89 \\
\texttt{Lemmas.EncloseN} & 354 & \texttt{Lemmas.DyadicBuild} & 250 \\
\texttt{Lemmas.TailPositive} & 42 & \texttt{Lemmas.DyadicSign} & 133 \\
\texttt{Lemmas.TailTest79} & 12 & \texttt{Lemmas.DyadicVtest} & 178 \\
\texttt{Lemmas.TailTest64} & 12 & \texttt{Lemmas.DyadicGap} & 114 \\
\texttt{Lemmas.RobustTerm} & 23 & \texttt{Lemmas.DyadicAssemble} & 179 \\
\texttt{Lemmas.VarianceMax} & 168 & \texttt{Lemmas.DyadicCert} & 213 \\
\texttt{Lemmas.Material} & 21 & \texttt{Lemmas.V3BookEq} & 142 \\
\texttt{Lemmas.VrunSound} & 298 & \texttt{Lemmas.V3BookReduced} & 66 \\
\texttt{Lemmas.PartialLedger} & 44 & \texttt{Lemmas.GlobalComplete} & 94 \\
\texttt{Lemmas.GexBridge} & 36 & \texttt{Lemmas.V3A} & 287 \\
\texttt{Lemmas.GexZero} & 20 & \texttt{Lemmas.V3B} & 320 \\
\texttt{Lemmas.Cluster} & 246 & \texttt{Lemmas.V3C} & 137 \\
\texttt{Lemmas.Centered} & 86 & \texttt{Lemmas.V3Bound} & 24 \\
\texttt{Lemmas.Shrink} & 36 & \texttt{Lemmas.DyadicErr} & 3 \\
\texttt{Lemmas.DyadicRoots} & 213 & \texttt{Lemmas.DyadicErrA} & 249 \\
\texttt{Lemmas.DyadicMargin} & 209 & \texttt{Lemmas.DyadicErrB} & 434 \\
\texttt{Lemmas.DyadicErrC} & 335 & \texttt{Lemmas.Remark42} & 409 \\
\midrule
\multicolumn{3}{@{}l}{development source (36 modules)} & 5647 \\
\multicolumn{3}{@{}l}{\texttt{src/Main.lean}} & 20 \\
\multicolumn{3}{@{}l}{total transitive closure of \texttt{src/Main.lean}} & 5667 \\
\multicolumn{3}{@{}l}{\texttt{Challenge.lean} (specification, not imported)} & 268 \\
\bottomrule
\end{tabular}
\end{table}

\smallskip\noindent\textbf{Hashes.}\ The specification and the development root are pinned by
SHA-256:
\[
\begin{aligned}
  \texttt{Challenge.lean}:&\quad
  \texttt{5a6e2a0e7a24d5e64c0c56c83ef709c41876687d26f33b3fe9fef86959f78666},\\
  \texttt{src/Main.lean}:&\quad
  \texttt{660267b9ac28c5d1a28679319f9f4c68e718e599c0e344fe3e5ccc5c0f85fb76}.
\end{aligned}
\]
The first is the digest of the problem statement; the second is the digest
recorded by the comparator as the solution digest. The Lean tree was not
modified after the comparator run recorded here.

\smallskip\noindent\textbf{Kernels and axioms.}\ The development was replayed by the six
external and internal kernels of the paranoid comparator:
\begin{itemize}[itemsep=1pt,topsep=2pt]
\item nanoda accepted the exported proof terms;
\item Lean's own kernel in paranoid mode accepted them;
\item \texttt{lean4lean} checked 48841 declarations and accepted;
\item \texttt{con-leche} accepted 48844 declarations in verified mode;
\item \texttt{con-ron} accepted 48844 declarations in verified mode;
\item Lean's default kernel accepted them;
\end{itemize}
and the comparator terminated with \texttt{Your solution is okay!}. The
exported set consists of the 19 theorems together with the definitions they
mention and the standard axioms. For each of the 19 statements,
\texttt{\#print axioms} reports exactly
\[
  \texttt{propext},\quad \texttt{Classical.choice},\quad \texttt{Quot.sound},
\]
the standard non-constructive principles of mathlib; no other axiom, no
\texttt{sorry}, and no compiler-trust step occurs in the development (the
string search for \texttt{sorry}, \texttt{admit}, \texttt{axiom} and
\texttt{native\_decide} over the 36 modules finds nothing).

\smallskip\noindent\textbf{Lineage receipts.}\ Table~\ref{tab:lineage} lists the companion
workspaces referred to in Section~\ref{sec:intro}, with their statement
digests and verification status. The V5 workspace is included for the record of
what changed: its \texttt{terminate} statement, a uniform-small-cell claim about
its two local predicates, is replaced here by Theorem~\ref{thm:dyadic}. Its
kernel-checked disproof (witness: the degenerate cell $l=r=2$, $N=1$ for
$(1,0,1)$ on $\Icc{2,3}$, whose value box is $\Icc{0,1/3}$) has digest
\sha{515882079d1901c2f7fb8126c95592e9}{efc2230d838566bea8cc225abbc2eb07}.

\begin{table}[t]
\centering
\scriptsize
\caption{The companion formalizations; all workspace names carry the prefix
\texttt{sharkquant-}. ``Six'' means accepted by nanoda, lean-default,
leanchecker-paranoid, lean4lean, con-leche and con-ron, as in the text.
``Disproof'' records the accepted disproof of the V5 \texttt{terminate}
statement (witness described in Section~\ref{sec:scope}).}
\label{tab:lineage}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{5.35cm} >{\raggedright\arraybackslash}p{1.35cm} >{\raggedright\arraybackslash}p{5.65cm} l@{}}
\toprule
Workspace & Status & Statement digest (SHA-256) & Kernels \\
\midrule
\texttt{gamma-zero-geometry-v2} & verified & \sha{99875a6032d915009839598498844414}{5fc788c111e75a1df7968756c09a52b7} & six \\
\addlinespace
\texttt{gaussian-width-layer-theorem-v3} & verified & \sha{9adbce974b284fcdf824cfa4d1a74295}{1f461f90edeaab3ccdaa25ce3558fb9e} & six \\
\addlinespace
\texttt{certified-gamma-flip-v4} & verified & \sha{f9d503d7d1f9964d07b00531a381b2aa}{874ed0d27cb88e79c3463fe3098d2e31} & six \\
\addlinespace
\texttt{adaptive-flip-certification-v5} & disproved & \sha{a1058ad5fb855c4c15bc45ad9e0abd46}{369b620a303843566b03893bd41ed6f5} & disproof \\
\addlinespace
\texttt{adaptive-flip-certification-v6} & verified & \sha{5a6e2a0e7a24d5e64c0c56c83ef709c4}{1876687d26f33b3fe9fef86959f78666} & six \\
\bottomrule
\end{tabular}
\end{table}

\smallskip\noindent\textbf{A worked instance of the checker.}\ To exhibit an accepted adaptive
partition rather than only a theorem about them, take the two-term book
\[
  \Bk_\ast=\big((1,0,1),\ (-1,1,1)\big),\qquad L=0,\quad R=1 .
\]
Here $\F_{\Bk_\ast}(x)=e^{-x^2/2}-e^{-(x-1)^2/2}$, which has the unique zero
$x=1/2$ (since $\F_{\Bk_\ast}(x)=e^{-x^2/2}(1-e^{x-1/2})$), and
$\F_{\Bk_\ast}'(1/2)=-(1/2)e^{-1/8}-(1/2)e^{-1/8}=-e^{-1/8}\ne0$; the endpoint
values are nonzeros by the displayed formula. At resolution $N=4=2^2$ and
$K=1$ the bracket of $1/2$ is
$[\lfloor 2\rfloor-1,\lceil2\rceil+1]=[1,3]$, giving the three-cell partition
of Table~\ref{tab:instance}; all three cells pass $\vtest$, the chain condition
holds, and $\vrun$ returns the one-element list consisting of the bracket cell.
On the dyadic grid $\{0,1/2,1\}$ at resolution $N=2$ no cell list passes: the
only possible tilings are the single cell $\Icc{0,1}$ and the two unit cells
$\Icc{0,1/2}$, $\Icc{1/2,1}$. For $\Icc{0,1}$ the value box is
$\Icc{-7/16,7/16}$ and the slope box is $\Icc{-2,0}$, whose upper endpoint is
$0$; the unit cell $\Icc{0,1/2}$ has value box $\Icc{-511/73984,7/16}$ and
$\Icc{1/2,1}$ has value box $\Icc{-7/16,511/73984}$, so neither passes
$\away$, while flagging either unit cell fails at the endpoint $1/2$, where the
point box contains the zero $\F_{\Bk_\ast}(1/2)=0$. (With endpoints outside the
dyadic grid a three-cell list at $N=2$ can pass; the statement is about the
dyadic grid the theorem produces.) All
numbers in the table are six-decimal renderings of exact rationals computed by
an independent rational transcription of Definition~\ref{def:boxes}; they are
an illustration and carry no certified content.

\begin{table}[t]
\centering
\small
\caption{A three-cell adaptive certificate for $\Bk_\ast$ on $\Icc{0,1}$ at
$N=4$. The middle cell is flagged: its point boxes at $1/4$ and $3/4$ are
$[0.207110,0.222304]$ and $[-0.222304,-0.207110]$ (opposite signs), and its
slope box is strictly negative. The outer cells are separated from zero on
their value boxes. Values are rounded from exact rationals.}
\label{tab:instance}
\begin{tabular}{@{}l c c l l c@{}}
\toprule
Cell & $N$ & flip & value box $V_{\Bk_\ast,4}(l,r)$ & slope box $D_{\Bk_\ast,4}(l,r)$ & $\vtest$ \\
\midrule
$[0,\ 1/4]$ & $4$ & $0$ &
$[\,\phantom{-}0.207110,\ \phantom{-}0.413818\,]$ & $[\,-1.012005,\ -0.439636\,]$ & true \\
$[1/4,\ 3/4]$ & $4$ & $1$ &
$[\,-0.222304,\ \phantom{-}0.222304\,]$ & $[\,-1.454026,\ -0.373524\,]$ & true \\
$[3/4,\ 1]$ & $4$ & $0$ &
$[\,-0.413818,\ -0.207110\,]$ & $[\,-1.012005,\ -0.439636\,]$ & true \\
\bottomrule
\end{tabular}
\end{table}

\smallskip\noindent\textbf{Trust boundary.} The formal content of the paper falls
into four layers.
\begin{itemize}[itemsep=1pt,topsep=2pt,leftmargin=1.4em]
\item \emph{Exported theorems.} The 19 statements of
Appendix~\ref{app:statements} are the specification; they are the ones replayed
by the six-kernel comparator and discharged with the three standard axioms
(Tables~\ref{tab:statements} and~\ref{tab:lineage}).
\item \emph{Ported helpers.} The width-layer bound of
Theorem~\ref{thm:widthlayer} and the supporting lemmas of the modules listed in
Table~\ref{tab:modules} are proved inside the same Lean tree and checked by the
same build, but they are not among the 19 exported targets; the paper states
them for use.
\item \emph{Human corollaries.} Statements obtained by combining formal theorems
with elementary arithmetic are not separate top-level formal theorems: the exact
two-point zero set and simplicity of Corollary~\ref{cor:sharp}; the least
resolution $79$, the statement that every positive integer $N\le78$ gives a zero
lower endpoint, and the deduction that every subcell of $[12,25/2]$ fails at
$N=64$ in Proposition~\ref{prop:tailtest}; the exact sign bound $-541/2850<0$ in
the proof of Theorem~\ref{thm:unused}; the strictness example of
Remark~\ref{rem:onesided}; and the counterexamples quoted in
Section~\ref{sec:discussion}.
\item \emph{Illustrative computations.} The decimal logarithms of
Table~\ref{tab:tail}, the value $x^\ast\approx2.3013$ in
Corollary~\ref{cor:sharp}, the rounded entries of Table~\ref{tab:instance}, and
the curves of Figure~\ref{fig:hero} are drawn or rounded outside the kernel.
The one-contract identity $\mathrm{gex}_c(x)=e^x\mathrm{term}_c(x)$ and its zero
set are formal (Propositions~\ref{prop:gexbridge} and~\ref{prop:gexzero}); what
is not formal is the reading of a book of vanillas as a real signed mixture and
the passage from real contract parameters to a rational book by rounding, which
the introduction presents as a model only.
\end{itemize}

\begin{remark}[Provenance]\label{rem:provenance}
The development was verified on December 17, 2026 in paranoid comparator mode
with the six kernels listed above; the recorded digests are those printed in
this section, and the comparator log ends with the acceptance message quoted.
All theorems, definitions and proofs are in the public Lean tree of the project
workspace; the paper is typeset from the same tree.
\end{remark}
\section{Discussion}\label{sec:discussion}

\subsection{What the adaptive certificate buys}

A book's gamma exposure is, up to the positive factor $e^x$, a signed Gaussian
mixture; the question a desk asks is not only what the gamma is at a point but
on which bands the book is long convexity and how often that changes. The
fixed-padding checker of the companion $v_4$ development certifies any supplied
partition that passes its tests; keeping the exponents below $64$ does not
ensure that such a partition exists. The present development makes the padding
a parameter: for a single positive term with $q_t(l,r)<N$ the lower
endpoint of its value box is strictly positive
(Proposition~\ref{prop:tailpositive}), so the zero lower endpoint that blocked
far-tail terms at $N=64$ no longer occurs for that term. On the concrete tail
term $t=(1,0,1)$ on $[12,25/2]$ the threshold is exact: $N=64$ fails, $N=79$
succeeds, and $79$ is the least positive integer above $q_t=625/8$
(Proposition~\ref{prop:tailtest}). Positivity of a single summand's lower
endpoint is not a termination criterion, however. In a sum another summand can
dominate: adding $(1,12,1)$ to $(1,0,1)$ on $[12,25/2]$ makes the $N=64$ value
box strictly positive, since the second summand has lower endpoint
$(511/512)^{64}>0$. Conversely, small exponents do not guarantee acceptance at
a fixed resolution: for the book $(1,0,1),(-999/1000,0,1)$ on $[0,1]$ all
exponents are at most $1/2$ and $\F_\Bk>0$ everywhere, yet the $N=64$ point box
at $1$ is the interval $[-0.001761600,\,0.002974651]$ (rounded), which contains
zero, and no cell covering $1$ separates its value box from zero. (Both
computations are elementary and outside the formal statements.)

Beyond the single cell, Theorem~\ref{thm:main} shows that the adaptive parameter
does not have to be chosen per cell at all: one dyadic resolution $N=2^k$,
taken large enough, supports a full accepted partition whose cells have bounded
span $J=2K+2$ grid steps. The bracket depth $K$ is fixed by the book through
$W<Km$, and the three thresholds $T_1,T_2,T_3$ are explicit in the margin data.
If the accepted partition saturates the refined bound of the width-layer
theorem and all grouped key masses of the book are nonzero,
Theorem~\ref{thm:global} promotes the band statement to a statement about the
whole real line: the certified simple zeros are all the zeros. The
auxiliary results --- the robustness theorems for coefficient and variance
intervals and the materiality criterion --- are the pieces a checker that
accepts interval-valued data would use.

Two features matter in practice. First, the verdicts are strict rational
inequalities: there is no tolerance to tune and no rounding to audit, and an
accepted cell is a certificate that any reader can replay in exact arithmetic.
Second, the certificate is local: each cell carries its own claim, the bracket
and gap arguments are local, and a failed cell says where the enclosure was too
loose or the resolution too small.

\subsection{What it does not buy}

The theorem is an existence statement. It does not give an algorithm that finds
the tiling, nor a bound on the time such a search would take, nor a proof that a
particular adaptive refinement strategy terminates; the margin data on which
$k_0$ depends are obtained by compactness. Acceptance is sufficient, not
necessary: a rejected partition may merely be too coarse or badly placed. The
statement excludes multiple zeros and zeros at the band endpoints. A cell
containing a tangential zero ($f(z)=f'(z)=0$ at an interior point $z$) can never
pass the checker: the value box of an unflagged cell contains $0=f(z)$, so
$\away$ fails, and for a flagged cell the slope box contains $0=f'(z)$, so
$\away(D)$ fails. The endpoint-sign test $\opp$ alone is weaker: on a wide
flagged cell that also contains a separate simple crossing the point boxes can
have opposite signs while the slope box still rejects the cell. The earlier
local-test termination claim of the companion $v_5$ workspace is false: its
\texttt{SQ5.terminate} quantifies over every $N>0$ and every rational interval of
small length with nonzero endpoint values, without requiring $l<r$, and asserts
that one of the two local predicates \texttt{testNoZero} or \texttt{testSimple}
holds; on the zero-free book $(1,0,1)$ over $\Icc{2,3}$ it fails at the fixed
resolution $N=1$. The degenerate cell $l=r=2$ is the witness chosen in the
kernel-checked disproof, but degeneracy is not the cause: at $N=1$ the same book
fails on every nondegenerate cell $\Icc{2,2+\delta'}$ with rational
$0<\delta'\le1$, and these can be arbitrarily short. The V5 tiling checker
already requires $c.l<c.r$ in \texttt{vchain}, as does the present one: a point
cell that satisfies \texttt{vtest} (the point $l=r=2$ does at $N=10$) makes
\texttt{vchain} false, so the disproof concerns the local-test claim and not the
tiling checker. The $v_4$ checker is sound as a local checker, and its enclosure
theorem applies to every cell, passing or not; what it does not supply is a
guarantee that an accepted partition exists at a fixed resolution.

The output is a list of cells and an existential witness per flagged cell, not
a list of decimal zeros; locating the zeros numerically is a separate
computation, and the decimals in this paper are illustrations. The saturation
hypothesis $|\mathit{out}|=C$ in Theorem~\ref{thm:global} is a genuine
restriction: the two-term book $\mathrm{AB}$ has refined bound $2$ and no zeros,
so no certified partition of any band can reach $C$ there, and the refined
bound is not a prediction of the count.

The ambient space is a line: there is no degree theory, no winding number and
no higher-dimensional version claimed. The financial reading is a model, not a
market claim: the derivation of \eqref{eq:F} from Black--Scholes uses one
volatility per vanilla and produces a real mixture up to the positive factor
$e^x$, not an exact rational book; the theorems say nothing about the smile,
about rounding to rational data, or about whether the model is good.

\subsection{Natural continuations}

Three directions suggest themselves as problems rather than claims.
(a) An effective version: can the margin data $(\varepsilon,m,\beta)$ be
computed from the rational book by a certified procedure, so that $k_0$ and $J$
become explicit functions of $\Bk$ and $\Icc{L,R}$ rather than existentially
quantified data? The bracket and gap lemmas of Section~\ref{sec:dyadic} already
isolate exactly which rational inequalities would have to be certified.
(b) An algorithmic dyadic search: given a book with simple zeros, is there a
procedure that finds the accepted dyadic partition in time polynomial in the
output size? The existence theorem supplies the target object; a search would
need to locate the brackets without knowing $Z$.
(c) Interval-valued inputs: the robustness theorems prove that a coefficient in
a rational interval and a variance in a real interval are handled by the same
kernel boxes and by a monotonicity reduction, respectively; incorporating both
into the checker would allow books whose parameters come from calibration
intervals rather than exact rationals.

\appendix
\section{The formal statements}\label{app:statements}

For reference we record the nineteen statements of the specification file in the
notation of this paper, in the order in which they appear there. In the Lean
file the book $\Bk$ is a list of triples of rationals, cells are structures, and
the quantifiers range over \texttt{List}, $\Q$ and $\R$ as displayed below. The
executable predicates --- \texttt{valid}, \texttt{test}, \texttt{chain},
\texttt{check}, \texttt{vtest}, \texttt{vchain}, \texttt{vcheck}, and the
verdicts \texttt{away} and \texttt{opp} --- are Boolean-valued functions
evaluated by exact rational comparison. The predicates \texttt{Inside},
\texttt{Correct}, \texttt{Complete} and \texttt{Reduced} are
\texttt{Prop}-valued, and \texttt{Closed} is the interval itself as a subset of
$\R$. The names are the exported theorem names of the development.

\medskip
\noindent\textbf{A.1 (\texttt{SQ6.encloseN}).} For every valid book $\Bk$, every
$N\ge1$, all rationals $l\le r$ and every real $x\in\Icc{l,r}$,
$\F_\Bk(x)\in V_{\Bk,N}(l,r)$ and $\F_\Bk'(x)\in D_{\Bk,N}(l,r)$.

\smallskip
\noindent\textbf{A.2 (\texttt{SQ6.tail\_positive}).} For every term
$t=(a,\mu,v)$ with $v>0$, $a>0$, every $N\ge1$ and all rationals $l,r$ with
$q_t(l,r)<N$, the lower endpoint of $V_{\{t\},N}(l,r)$ is strictly positive.

\smallskip
\noindent\textbf{A.3 (\texttt{SQ6.tailtest\_79}).}
$\away\big(V_{\{(1,0,1)\},79}(12,25/2)\big)=\mathrm{true}$.

\smallskip
\noindent\textbf{A.4 (\texttt{SQ6.tailtest\_64\_fails}).}
$\away\big(V_{\{(1,0,1)\},64}(12,25/2)\big)=\mathrm{false}$.

\smallskip
\noindent\textbf{A.5 (\texttt{SQ6.vrun\_sound}).} For every book $\Bk$, all
rationals $L,R$ and all finite lists $\Cs,\mathit{out}$ of adaptive cells, if
$\vrun(\Bk,L,R,\Cs)=\mathrm{some}(\mathit{out})$, then $\Bk$ is valid, $0<c.N$
for all $c\in\Cs$, and $\Complete(\F_\Bk,L,R,\Cs^\square,\mathit{out}^\square)$
holds.

\smallskip
\noindent\textbf{A.6 (\texttt{SQ6.partial\_ledger}).} For every book $\Bk$, all
rationals $L,R$, and all finite lists $\Cs,\mathit{out},\mathit{sub}$ of
adaptive cells with $\vrun(\Bk,L,R,\Cs)=\mathrm{some}(\mathit{out})$ and
$\mathit{sub}\subseteq\Cs$, for every real $x$ covered by a cell of
$\mathit{sub}$,
\[
  \F_\Bk(x)=0\iff
  \exists c\in\mathit{sub}:\
  c.\mathrm{flip}=1,\ x\in\Closed(c),\ 
  \forall y\in\Closed(c),\ \F_\Bk(y)=0\Rightarrow y=x .
\]

\smallskip
\noindent\textbf{A.7 (\texttt{SQ6.material}).} For every valid book $\Bk$,
adaptive cell $c=(l,r,N,\varphi)$ with $N>0$, $l<r$, and rational
$\varepsilon$ with $-\varepsilon<V_{\Bk,N}^-(l,r)$ and
$V_{\Bk,N}^+(l,r)<\varepsilon$, one has $|\F_\Bk(x)|<\varepsilon$ for all
$x\in\Icc{l,r}$.

\smallskip
\noindent\textbf{A.8 (\texttt{SQ6.gex\_bridge}).} For every contract $c$ with
$K>0$ and every $x\in\R$, $\mathrm{gex}_c(x)=e^x\,\mathrm{term}_c(x)$.

\smallskip
\noindent\textbf{A.9 (\texttt{SQ6.gex\_zero\_iff}).} For every contract $c$ with
$K>0$ and every $x\in\R$,
$\mathrm{gex}_c(x)=0\iff \mathrm{term}_c(x)=0$.

\smallskip
\noindent\textbf{A.10 (\texttt{SQ6.cluster}).} For every book $\Bk$, cell
$c=(l,r,\varphi)$ with $l<r$, and rational $\kappa>0$ with
$\kappa\le|\F_\Bk''(x)|$ for all $x\in\Closed(c)$: every finite set $S$ of zeros
of $\F_\Bk$ in $\Closed(c)$ has $|S|\le2$; and if
$\F_\Bk(l)\F_\Bk(r)<0$, then there is $z\in\Ioo{l,r}$ with $\F_\Bk(z)=0$,
$\F_\Bk'(z)\ne0$, and $\F_\Bk(y)=0\Rightarrow y=z$ for all $y\in\Closed(c)$.

\smallskip
\noindent\textbf{A.11 (\texttt{SQ6.centered}).} For every book $\Bk$, cell
$c$ with $l<r$, and $M_2\in\R$ with $|\F_\Bk''(x)|\le M_2$ on $\Closed(c)$,
for every $x\in\Closed(c)$,
\[
  \big|\F_\Bk(x)-\F_\Bk(\midpt(c))-\F_\Bk'(\midpt(c))(x-\midpt(c))\big|
  \le \frac{M_2}{2}(x-\midpt(c))^2 .
\]

\smallskip
\noindent\textbf{A.12 (\texttt{SQ6.shrink}).} Under the hypotheses of A.11, for
every $x\in\Closed(c)$ the left side is at most $\frac{M_2}{2}\rad(c)^2$.

\smallskip
\noindent\textbf{A.13 (\texttt{SQ6.dyadic\_cert\_exists}).} As in
Theorem~\ref{thm:main}: for every valid book $\Bk$ and rationals $L<R$ with
$\F_\Bk(L)\ne0$, $\F_\Bk(R)\ne0$ and every zero of $\F_\Bk$ in $\Icc{L,R}$
simple, there are $k_0,J\in\mathbb N$ with $J\ge1$ such that for every
$k\ge k_0$ there are lists $\Cs,\mathit{out}$ of adaptive cells with
$\vrun(\Bk,L,R,\Cs)=\mathrm{some}(\mathit{out})$, and every $c\in\Cs$ has
$c.N=2^k$ and admits $i<j\le2^k$ with $j\le i+J$ and
$c.l=L+i(R-L)/2^k$, $c.r=L+j(R-L)/2^k$.

\smallskip
\noindent\textbf{A.14 (\texttt{SQ6.robust\_term}).} For every term
$t=(a,\mu,v)$, rationals $a_{\rm lo}\le a\le a_{\rm hi}$, $N\ge1$, $l\le r$,
real $x\in\Icc{l,r}$ and $v>0$,
$a\exp(-(x-\mu)^2/(2v))\in\Icc{a_{\rm lo},a_{\rm hi}}\otimes\kappa_t(l,r;N)$.

\smallskip
\noindent\textbf{A.15 (\texttt{SQ6.variance\_max}).} For $s\ge0$,
$0<v_{\rm lo}\le v_{\rm hi}$ and every $v\in\Icc{v_{\rm lo},v_{\rm hi}}$,
\[
  \frac{e^{-s/(2v)}}{\sqrt{2\pi v}}\le
  \frac{e^{-s/(2v^\ast)}}{\sqrt{2\pi v^\ast}},
  \qquad v^\ast=\min(\max(s,v_{\rm lo}),v_{\rm hi}).
\]

\smallskip
\noindent\textbf{A.16 (\texttt{SQ6.v3book\_eq}).} For every valid book $\Bk$
and every $x\in\R$, $G_{v_3(\Bk)}(x)=\F_\Bk(x)$.

\smallskip
\noindent\textbf{A.17 (\texttt{SQ6.v3book\_reduced}).} For every valid book
$\Bk\ne\emptyset$ with all key masses nonzero, $v_3(\Bk)$ is reduced.

\smallskip
\noindent\textbf{A.18 (\texttt{SQ6.global\_complete}).} For every valid
nonempty book $\Bk$ with all key masses nonzero, all rationals $L,R$, all
lists $\Cs,\mathit{out}$ of adaptive cells, and every $C\in\mathbb N$: if
$\vrun(\Bk,L,R,\Cs)=\mathrm{some}(\mathit{out})$,
$C=\mathrm{refined}(v_3(\Bk))$ and $|\mathit{out}|=C$, then there is an
injective $z\colon\{1,\dots,C\}\to\R$ with $\F_\Bk(z_i)=0$,
$\F_\Bk'(z_i)\ne0$ for all $i$, and
$\F_\Bk(x)=0\iff\exists i,\ x=z_i$ for every $x\in\R$.

\smallskip
\noindent\textbf{A.19 (\texttt{SQ6.remark42\_unused\_allowance}).} For the
density books $\mathrm{AB}$ and $\mathrm{ABC}$: both are reduced;
$G_{\mathrm{AB}}(x)<0$ for all $x\in\R$; $H_{\mathrm{ABC}}(3,0)>0$;
$D_{\mathrm{ABC}}(3)=0$; $\mathrm{refined}(\mathrm{AB})=2$;
$\mathrm{refined}(\mathrm{ABC})=2$; and there are $x_1,x_2\in\R$ with
$x_1<0<x_2$ and $G_{\mathrm{ABC}}(x_1)=G_{\mathrm{ABC}}(x_2)=0$.

\medskip
All nineteen are complete; the development proves nothing about the
specification file, whose \texttt{sorry} placeholders are the statements
themselves.

\end{document}